\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern,microtype}
\usepackage{booktabs,tabularx,array}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.5cm]{geometry}
\usepackage{xcolor,framed,xspace,placeins}
\usepackage{pgfplots}
\pgfplotsset{compat=1.17}
\usetikzlibrary{positioning,arrows.meta}
\usepackage{hyperref}

\definecolor{linkcolor}{HTML}{0F4F9E}
\definecolor{oursc}{HTML}{0F4F9E}
\definecolor{soac}{HTML}{B5480A}
\definecolor{thirdc}{HTML}{2FA37C}
\definecolor{fourthc}{HTML}{A06CD5}
\hypersetup{
  colorlinks=true, linkcolor=linkcolor, citecolor=linkcolor, urlcolor=linkcolor,
  pdfauthor={Adrien Portier},
  pdftitle={Uniqueness in law for calibrated local-stochastic volatility models}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\oointerval}[2]{\mathopen{]}#1,#2\mathclose{[}}
\newcommand{\cointerval}[2]{\mathopen{[}#1,#2\mathclose{[}}
\newcommand{\ocinterval}[2]{\mathopen{]}#1,#2\mathclose{]}}
\newcommand{\PP}{\mathrm{P}}
\newcommand{\EE}{\mathrm{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\defeq}{\triangleq}
\newcommand{\eps}{\varepsilon}
\newcommand{\am}{a_-}
\newcommand{\ap}{a_+}
\newcommand{\cG}{\mathcal G}
\newcommand{\cF}{\mathcal F}
\newcommand{\cH}{\mathcal H}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\fint}{\oint}
\newcommand{\us}{\textbf{\color{oursc}This paper}\xspace}
\newcommand{\soa}{\textbf{\color{soac}Previous results}\xspace}

\newenvironment{mainresult}
  {%
   \MakeFramed{\advance\hsize-\width\FrameRestore}}
  {\endMakeFramed}

\title{Uniqueness in law\\for calibrated local-stochastic volatility models}
\author{Adrien Portier\thanks{\href{mailto:portier.adrien@outlook.com}{portier.adrien@outlook.com}.}\\[2pt]
\small Master's student in Actuarial Science, UCLouvain, Belgium}
\date{}

\begin{document}

\maketitle

\begin{abstract}
In a calibrated local-stochastic volatility model, the law of the solution enters its own equation through the conditional expectation of the squared volatility given the price. The prices of the vanilla options determine those of path-dependent options only if this equation has one solution. A companion paper proves that solutions exist and that a version of the particle method used in banks converges to the set of all solutions. This paper proves, in two cases, that there is only one solution. In these cases, the calibrated model exists, is unique, depends continuously on the market local volatility, and is the limit of the particle method.

In both papers, the initial price is known, the market local volatility is H\"older continuous, bounded and bounded away from zero, and the stochastic volatility need not be Markovian. Here it lies between two positive bounds with an arbitrary ratio. In the first case, the volatility is updated at fixed dates, and its correlation $\rho\in[-1,1]$ with the price is arbitrary. For $|\rho|=1$ the volatility has to be a function of the price noise and of independent noise, and its value at a date has to be predictable up to a power of the remaining time. The second case is continuous time with $|\rho|<1$ and a volatility driven by diffusions, jump processes or fractional kernels of any Hurst exponent in $]0,1[$. Two solutions that agree up to some positive time then agree forever, which was known for Markov chains and for diffusion factors if the local volatility is smooth. Hence the solution is unique if the volatility is deterministic during an arbitrarily short first period.

At positive times, the conditional law of the volatility given the price is H\"older continuous in every solution. Uniqueness remains open in general for a volatility without bounds and, in continuous time, for $|\rho|=1$ and for a volatility that moves from the initial time on.
\end{abstract}



\section{Introduction}\label{sec:intro}

\subsection{The question}

Let $X$ be the logarithm of a forward price and let $A$ be the square of a stochastic volatility. Let $\sigma(t,x)$ be the local volatility of the market, which Dupire's formula~\cite{Dupire1994} gives from the prices of the vanilla options. The calibrated local-stochastic volatility model is
\begin{equation}\label{eq:model}
dX_t=\sigma(t,X_t)\sqrt{\frac{A_t}{V(t,X_t)}}\,dW_t-\frac12\,\sigma^2(t,X_t)\,\frac{A_t}{V(t,X_t)}\,dt,\qquad V(t,x)=\EE\!\left[A_t\mid X_t=x\right].
\end{equation}
The Brownian motion $W$ has the correlation $\rho$ with the Brownian motion $B$ that drives the volatility. By Gy\"ongy's theorem~\cite{Gyongy1986}, every solution gives the market price to every vanilla option. Banks compute the function $V$ with the particle method of Guyon and Henry-Labord\`ere~\cite{GuyonHL2012} and then price exotic options with the model.

The vanilla prices determine the law of $X_t$ at each date, but not the law of the path. If~\eqref{eq:model} had two solutions, then the same market data and the same volatility process would give two prices to a barrier option, and two correct programs could disagree. Rubtsov~\cite{Rubtsov2026b} explains the same motivation. The standard theory of McKean--Vlasov equations does not apply. It needs a continuous dependence on the law, and a conditional expectation does not depend continuously on the joint law for the usual distances.

\paragraph{Two companion papers.} The model raises two questions. Does the particle method converge to a solution of~\eqref{eq:model}, and does a solution therefore exist? Is there only one solution? The paper~\cite{PortierParticle} answers the first question, and the present paper answers the second one. The setting is the same: a known initial price, a local volatility $\sigma$ that is H\"older continuous, bounded and bounded away from zero, and a volatility that need not be Markovian and lies between two positive bounds with an arbitrary ratio. If the volatility is updated at fixed dates, the two papers together show that the calibrated model exists, is unique, and is the limit of the particle method, for every $\rho\in[-1,1]$, with an additional condition on the volatility if $|\rho|=1$. Theorem~\ref{thm:synthesis} gives the precise statement, and also covers continuous time for $|\rho|<1$ after a first period in which the volatility is deterministic. Without bounds on the volatility, \cite[Theorem~1.3]{PortierParticle} proves existence and convergence to the set of solutions, and uniqueness is open.

\subsection{Results}

Let $0<\am\le\ap$ and let $r=\ap/\am$ be the ratio between the extreme squared volatilities. We always assume the following, as in the convergence theorem of~\cite{PortierParticle} for a volatility with bounds.
\begin{enumerate}
\item[\textup{(H1)}] The initial log price $x_0$ is known. The local volatility $\sigma$ is H\"older continuous on $[0,T]\times\R$, bounded, and bounded away from $0$.
\item[\textup{(H2)}] The process $A$ is c\`adl\`ag with $\am\le A_t\le\ap$. It is adapted to the filtration of the volatility, which contains $B$ and possibly other sources of noise and is independent of the Brownian motion $B^\perp$ in the decomposition $W=\rho B+\sqrt{1-\rho^2}\,B^\perp$.
\end{enumerate}
If the volatility has several factors, then $B$ is the normalized projection of $W$ on their Brownian motions. In this case $|\rho|<1$ means that $W$ is not a linear combination of these Brownian motions. This is more than the condition that each correlation is smaller than $1$ in absolute value. The \emph{scenario} consists of the noise of the volatility and of $B^\perp$. It is defined with the notion of solution in Section~\ref{sec:setting}. A solution is called a \emph{calibrated model}. It is a weak solution of~\eqref{eq:model} in which the price does not anticipate the volatility. The model is \emph{unique in law} if the joint law of the price path and the scenario is the same for all calibrated models.

In continuous time we need to know how fast $A$ can move.
\begin{enumerate}
\item[\textup{(H3)}] There are $H\in\oointerval01$, $C$ and an integer $d\ge0$ such that, for $0\le s<t\le T$,
\begin{equation}\label{eq:H3}
|A_t-A_s|\le C\Bigl(\Delta_{s,t}+\sum_{j=1}^d\bigl|Y^j_t-Y^j_s\bigr|\Bigr),\qquad Y^j_t=\int_0^tK_j(t-u)\,g_j(u)\,dB^j_u .
\end{equation}
Here $\Delta_{s,t}\ge0$ is a function of the scenario with $\EE[\Delta_{s,t}^2\mid\text{scenario up to }s]\le C(t-s)^{2H}$. The processes $B^j$ are Brownian motions for the filtration of the scenario, the processes $g_j$ are adapted to it and bounded by $C$, and the kernels satisfy $|K_j(u)|\le Cu^{H-1/2}$ and $|K_j'(u)|\le Cu^{H-3/2}$.
\end{enumerate}
The variable $\Delta_{s,t}$ covers diffusions, jump processes and deterministic functions of time. The processes $Y^j$ cover the Ornstein--Uhlenbeck factors of the Bergomi models and the fractional kernel $u^{H-1/2}$ of rough volatility. The next examples are proved in Section~\ref{ssec:examples}.

\begin{proposition}[Examples]\label{prop:examples}
Let $\mathsf c(a)=\min(\max(a,\am),\ap)$. Condition \textup{(H3)} holds for $A_t=\mathsf c(\mathsf A_t)$, where $\mathsf A$ is
\begin{enumerate}
\item[\textup{(a)}] the variance of a Heston model, or the square of the volatility of a SABR model, with $H=\frac12$;
\item[\textup{(b)}] the variance of a Bergomi model with any number of factors and a H\"older continuous forward variance curve;
\item[\textup{(c)}] the variance of the rough Bergomi model with any Hurst exponent in $\oointerval01$ and a H\"older continuous forward variance curve;
\item[\textup{(d)}] a positive function of a Markov chain with finitely many states, with $H=\frac12$;
\item[\textup{(e)}] an adapted solution of a Volterra equation
\[
\mathsf A_t=\xi(t)+\int_0^t(t-u)^{H_0-1/2}\bigl(b(\mathsf A_u)\,du+g(\mathsf A_u)\,dB_u\bigr),\qquad H_0\in\oointerval01,
\]
with a deterministic H\"older continuous function $\xi$ and bounded measurable functions $b$ and $g$.
\end{enumerate}
\end{proposition}

With $b(a)=k(\theta-\mathsf c(a))$ and $g(a)=\zeta\sqrt{\mathsf c(a)}$, the case~(e) is the rough Heston model with the capped variance in its coefficients. We cannot use the original coefficients, because the integrand of $B$ is then unbounded.

The first result describes one solution. Let $\ell(x)=(1+|x|)^{-1}$, and for $z\in\mathbb C\setminus[\am,\ap]$ let
\begin{equation}\label{eq:G}
G_z(t,x)\defeq\EE\Bigl[\frac{A_t}{A_t-z}\Bigm|X_t=x\Bigr].
\end{equation}
The functions $G_z$ determine the conditional law of $A_t$ given $X_t$. In particular, $V$ is the mean of $-zG_z$ over a circle around $[\am,\ap]$.

\begin{mainresult}
\begin{theorem}[Regularity]\label{thm:regularity}
Assume \textup{(H1)}, \textup{(H2)}, \textup{(H3)} and $\rho\in[-1,1]$. Let $t_*>0$. There are $\alpha>0$ and $C$ such that, in every calibrated model, $V$ has a version with
\[
|V(t,x)-V(t',x')|\le C\Bigl(\frac{|x-x'|+|t-t'|^{1/2}}{\ell(x)}\Bigr)^{\alpha}\qquad(t,t'\in[t_*,T],\ x,x'\in\R),
\]
and the same inequality holds for $G_z$, uniformly for $z$ at a distance of at least $\am/4$ from $[\am,\ap]$.
\end{theorem}
\end{mainresult}

The constants depend on $t_*$ and on the constants in the assumptions, but not on the model. Hence the leverage function $\sigma/\sqrt V$ of a calibrated model is H\"older continuous at positive times, also for a rough volatility and for $\rho=\pm1$. This is a statement about every solution, and it is the step that makes a comparison of two solutions possible. For one diffusion factor or a Markov chain, and for a smooth $\sigma$, it is due to Rubtsov~\cite[Theorem~2.3]{Rubtsov2026b}, with the same scale $\ell(x)$.

\begin{mainresult}
\begin{theorem}[Uniqueness in continuous time]\label{thm:continuous}
Assume \textup{(H1)}, \textup{(H2)}, \textup{(H3)} and $|\rho|<1$. Let $t_*\in\oointerval0T$. If the joint law of the scenario and of the price path on $[0,t_*]$ is the same in two calibrated models, then the two models have the same law on $[0,T]$. In particular, if $A$ is deterministic on $[0,t_1]$ for some $t_1>0$, then the calibrated model is unique in law.
\end{theorem}
\end{mainresult}

Uniqueness can therefore only fail at the initial time. This was known for a smooth $\sigma$ and several Markovian volatilities. For one diffusion factor or a Markov chain it is~\cite[Theorem~2.4(i)]{Rubtsov2026b}, where it is enough that the price and the factor have the same joint law at one positive time. For several smooth factors it is stated after~\cite[Theorem~5.1]{Portier2026}. In these cases the second claim was also known. It follows from~\cite[Theorem~2.4(ii)]{Rubtsov2026b}, applied from the time $t_1$ on, and from~\cite[Theorem~5.1(b)]{Portier2026} if $A$ is a smooth function of the time and of the factors. New here are volatilities that are not Markov processes and a local volatility that is only H\"older continuous. The period $[0,t_1]$ may be one day or one minute. In the model~(c), one may for example keep the forward variance curve until $t_1$ and use the kernel with $g(u)=\ind_{\{u\ge t_1\}}$. Without such a period, the value $V(t,x)$ for small $t$ and $x\ne x_0$ depends on rare events, for which we have no estimate (see Section~\ref{sec:open}).

In a simulation, the volatility is updated at the dates of a grid and is constant between them. Then the short first period is present automatically, and all correlations are possible. Let $0=t_0<t_1<\dots<t_n=T$ and
\begin{equation}\label{eq:dates}
A_t=A_k\qquad\text{for }t\in\cointerval{t_k}{t_{k+1}},\ k<n,
\end{equation}
where $A_0$ is a constant, $A_k$ is known at $t_k$, and $A_T=A_{n-1}$. The dates can be as close as one likes. Between the dates the price moves in continuous time, and $V$ remains unknown. This is different from a full discretization of~\eqref{eq:model}, in which $V$ is computed step by step and uniqueness is obvious. For $|\rho|=1$ we use the following condition.
\begin{enumerate}
\item[\textup{(R)}] The filtration of the volatility is generated by $B$ and by sources of noise that are independent of $B$. Moreover, there are $H>0$ and $C$ such that, for $1\le k<n$ and $s\in[t_{k-1},t_k[$, there is a variable $A_k^s\in[\am,\ap]$, known from the scenario up to $s$ and from these independent sources of noise, with $\EE[|A_k-A_k^s|^2\mid\text{scenario up to }s]\le C(t_k-s)^{2H}$.
\end{enumerate}

\begin{mainresult}
\begin{theorem}[Uniqueness for a volatility updated at dates]\label{thm:dates}
Assume \textup{(H1)}, \textup{(H2)} and~\eqref{eq:dates}. If $|\rho|<1$, or if $|\rho|=1$ and \textup{(R)} holds, then the calibrated model is unique in law.
\end{theorem}
\end{mainresult}

For $|\rho|<1$ nothing is assumed on the variables $A_k$ besides (H2). In particular, any volatility allowed by (H2) that starts from a known value can be frozen at the dates of a grid. The constants in the proof depend on the grid. Therefore the theorem does not give uniqueness in continuous time in the limit of finer and finer grids.

Condition (R) holds for the values at the dates $t_k$ of the processes (a) to (d) of Proposition~\ref{prop:examples}. It holds for the process~(e) if $b$ and $g$ are Lipschitz continuous, and in particular for the rough Heston model with the capped variance in its coefficients. This is proved in Section~\ref{ssec:examples}. Condition (R) excludes a variable such as $A_k=f(B_{t_k})$ with a discontinuous $f$.

\begin{remark}[Correlations that move]\label{rem:correlation}
The constant $\rho$ may be replaced by a process $\rho_t$ that is adapted to the filtration of the volatility. Theorem~\ref{thm:regularity} and its proof do not change. Theorems~\ref{thm:continuous} and~\ref{thm:dates} hold if $|\rho_t|\le\bar\rho$ for a constant $\bar\rho<1$, with $1-\rho_t^2\ge1-\bar\rho^2$ in place of $1-\rho^2$ in the proofs. For a correlation that is a function of one diffusion factor, this is the setting of~\cite{Rubtsov2026b}. The existence result quoted below is stated for a constant $\rho$.
\end{remark}

\subsection{Existence, uniqueness, stability and computation}\label{ssec:synthesis}

We now combine uniqueness with the results of~\cite{PortierParticle}. In the particle method, $N$ paths are simulated with the time step $h$, and $V$ is estimated at each step from the paths whose price is close to the nodes of a grid with the spacing $\eps$. An exponent $\lambda\in\ocinterval01$ and a cap $R_N$ enter a correction by the market density, and $\lambda=1$ is the method without correction. The exponent has to satisfy the condition~\cite[(1.6)]{PortierParticle}, which we call \emph{admissible}. By~\cite[Proposition~1.2]{PortierParticle}, $\lambda=1$ is admissible if $r<9+6\sqrt3$, and $\lambda=\min(1,4/(\sqrt r-1)^2)$ is admissible for every $r>1$.

\begin{theorem}[{\cite[Theorem~1.1(ii),~(iii)]{PortierParticle}}]\label{thm:companion}
Assume \textup{(H1)}, \textup{(H2)} and $\rho\in[-1,1]$, and let $\lambda$ be admissible. Let $N\to+\infty$, $h\to0$ and $\eps\to0$ with $N\eps\to+\infty$ and $R_N^{1-\lambda}h/\eps^2\to0$, where $R_N\to+\infty$ if $\lambda<1$.
\begin{enumerate}
\item[\textup{(i)}] Every subsequence has a further subsequence along which the estimate of $V$ and the empirical law of the paths and scenarios converge in law, and almost every limit is the function $V$ and the law of a calibrated model. In particular, calibrated models exist.
\item[\textup{(ii)}] If the calibrated model is unique in law, then the whole sequence converges. The estimates of $V$ converge in probability, locally in measure on $\ocinterval0T\times\R$, and $\frac1N\sum_i\Xi(X^i)\to\EE[\Xi(X)]$ in probability for every bounded payoff $\Xi$ that is almost surely continuous under the calibrated model.
\end{enumerate}
\end{theorem}

\begin{mainresult}
\begin{theorem}[The calibrated model]\label{thm:synthesis}
Assume the hypotheses of Theorem~\ref{thm:dates}, or those of Theorem~\ref{thm:continuous} with $A$ deterministic on $[0,t_1]$.
\begin{enumerate}
\item[\textup{(i)}] \textbf{Existence and uniqueness.} There is exactly one calibrated model in law. The price $\EE[\Xi(X)]$ of every bounded path-dependent payoff is a function of $\sigma$, of $\rho$ and of the law of the scenario.
\item[\textup{(ii)}] \textbf{Stability.} Let $\sigma_n$ satisfy \textup{(H1)} with constants that do not depend on $n$, and let $\sigma_n\to\sigma$ pointwise. Then the functions $V_n$ of the calibrated models for $\sigma_n$ converge to $V$ uniformly on $[t_*,T]\times[-R,R]$ for all $t_*>0$ and $R$, and the prices of every bounded payoff that is almost surely continuous under the calibrated model for $\sigma$ converge.
\item[\textup{(iii)}] \textbf{Computation.} In the regime of Theorem~\ref{thm:companion}, the function $V$ and the prices computed with the particle method converge in probability to those of this model, without extraction of a subsequence.
\end{enumerate}
\end{theorem}
\end{mainresult}

Existence and part~(iii) use Theorem~\ref{thm:companion}. Uniqueness and part~(ii), once existence is known, are proved here. By part~(ii), a small error in the local volatility gives a small error in the prices. For one diffusion factor with $\sqrt r\le\frac{27}4$ such a statement is in~\cite[Theorem~2.4]{Rubtsov2026a}. None of these results gives a rate.

\subsection{Comparison with the literature}

\begin{table}[t]
\centering\small
\caption{Uniqueness results for calibrated local-stochastic volatility models with the exact conditional expectation. All of them assume $\am\le A\le\ap$.}
\label{tab:literature}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{3.5cm}@{}}
\toprule
Result & Volatility & Correlation & Initial price\\
\midrule
\multicolumn{4}{@{}l}{\soa}\\[2pt]
Rubtsov~\cite[Thm~2.3]{Rubtsov2026a} & one diffusion factor, $\sqrt r\le\frac{27}4$ & $|\rho|<1$, may depend on the factor & known or sub-Gaussian\\[3pt]
Rubtsov~\cite[Thm~2.6, Rem.~8.4]{Rubtsov2026a} & Markov chain with two states, or $\sqrt r\le\frac{27}4$, or values that satisfy the condition of~\cite{JourdainZhou2020} & independent & finite fourth moment\\[3pt]
Rubtsov~\cite[Thm~2.4(i)]{Rubtsov2026b} & one diffusion factor or Markov chain, every $r$ & $|\rho|<1$, may depend on the factor; independent for the chain & known or sub-Gaussian; same law of price and factor at one positive time\\[3pt]
Rubtsov~\cite[Thm~2.4(ii)]{Rubtsov2026b} & as above, every $r$ & as above & random with a regular law\\[3pt]
Rubtsov~\cite[Thm~2.5]{Rubtsov2026b} & Markov chain, every $r$, with a local condition on the values, which holds outside finitely many hypersurfaces or if the largest value is reached by at most one jump~\cite[Cor.~2.6]{Rubtsov2026b} & independent & known\\[3pt]
Portier~\cite[Thm~5.1]{Portier2026} & several smooth factors, every $r$ & $|\rho|<1$ & random and regular, or known with a flat start; same law at one positive time\\
\midrule
\multicolumn{4}{@{}l}{\us}\\[2pt]
Theorem~\ref{thm:continuous} & every $r$, dependence on the past, several factors, rough, jumps, $\sigma$ H\"older & $|\rho|<1$, may depend on the volatility & known; same law on a first period, or deterministic volatility there\\[3pt]
Theorem~\ref{thm:dates} & every $r$, updated at dates, $\sigma$ H\"older & $\rho\in[-1,1]$, with (R) for $|\rho|=1$ & known\\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Existence.} Abergel and Tachet~\cite{AbergelTachet2010} proved existence for a short time on a bounded domain. Jourdain and Zhou~\cite{JourdainZhou2020} proved existence for a factor with finitely many values, under an algebraic condition on these values, and Djete~\cite{Djete2026} for a class of equations with little regularity. For a bounded diffusion factor, a strong solution exists for every ratio~\cite[Theorem~2.2]{Rubtsov2026a}, and Friz and Reisinger~\cite{FrizReisinger2026} obtain a solution as a limit of Markov chains. Dufetelle~\cite{Dufetelle2026} treats a large class of factors without bounds. For volatilities that are not Markovian, Liu~\cite{Liu2026} proves existence for $|\rho|<1$ in the rough Bergomi model and for a class of Gaussian Volterra kernels, and general volatilities are treated in~\cite{Portier2026,Portier2026b,PortierParticle}. Lacker, Shkolnikov and Zhang~\cite{LackerSZ2020} construct stationary solutions of a related equation. In a special case they also prove that the stationary solution is unique. Mustapha~\cite{Mustapha2024} proves strong existence and uniqueness for a regularized equation with a volatility that is constant in time.

\paragraph{Uniqueness.} Table~\ref{tab:literature} lists the results for the exact equation. They are recent preprints, and we do not use them in our proofs. The two papers of Rubtsov are the closest to ours. The first one contains the energy of the primitives on which all comparisons are based. It also proves uniqueness for every $r$ if one solution satisfies a uniform continuity condition up to the initial time~\cite[Theorem~2.5]{Rubtsov2026a}. The second one proves, for one diffusion factor or a Markov chain and a smooth $\sigma$, that the conditional law is H\"older continuous, and that two solutions can only separate at the initial time. It compares two solutions with an energy that is averaged over a circle in the complex plane. The weight of this energy contains the conditional law, which is replaced by its averages on the scale $1/(1+|x|)$. We use the same circle, the same cancellation and averages on the same scale in Section~\ref{sec:comparison}. A theorem of Beiglb\"ock, Hasenbichler, Pammer and Tissot-Daguette~\cite[Theorem~A.1]{BeiglbockHPT2026} implies uniqueness for every $r$ among the solutions with a smooth leverage function, as explained in~\cite[Section~1.4]{Rubtsov2026b}.

Our Sections~\ref{sec:linear} and~\ref{sec:family} follow~\cite[Section~5]{Rubtsov2026b} closely, with the same sequence of statements and the same arguments. Lemmas~\ref{lem:L2}, \ref{lem:profile}, \ref{lem:doubling} and~\ref{lem:contraction} correspond to Lemmas~5.3 to~5.6 there, Lemmas~\ref{lem:testing} and~\ref{lem:zerofree} to Lemmas~5.8 and~5.9, and our Proposition~\ref{prop:family} to Proposition~5.2 of that paper. We give complete proofs because the paper is not published. We make three changes, which are indicated where they occur. The errors in the equation have to be small only in mean square, the solution may have one jump in time, and the last step uses an analytic logarithm instead of roots of high order.

The following points are new, to our knowledge. The volatility need not be a Markov process, and there is no equation for the joint density of the price and a factor. Instead, we freeze $A$ at the beginning of short windows and control its increments under the condition that the price is near a given point (Section~\ref{sec:increments}). This is delicate for a rough volatility, because its next increment is partly known from the past and is therefore correlated with the position of the price. The comparison uses the density of the price given the volatility scenario, for which we prove a bound that does not depend on the scenario (Section~\ref{sec:density}), and a second energy for the difference of these densities. The local volatility is only H\"older continuous, which requires a new proof of the bounds on the market density at large prices (Lemma~\ref{lem:speed}). For a smooth $\sigma$ these bounds are~\cite[Proposition~4.3]{Rubtsov2026b}. Finally, the uniqueness for $\rho=\pm1$ and the regularity of $V$ at the dates at which the volatility is updated have no counterpart in the earlier papers.

\subsection{Idea of the proof}\label{ssec:idea}

\paragraph{One equation for each parameter.} Suppose that $A$ does not move on a period. For $z\notin[\am,\ap]$, let $m_z=p\,G_z$, where $p(t,\cdot)$ is the density of $X_t$. Since $\frac{a^2}{a-z}=a+z\,\frac a{a-z}$, It\^o's formula gives
\begin{equation}\label{eq:idea}
\partial_tm_z=\frac12(\partial_{xx}+\partial_x)\bigl(z\,L\,m_z+\sigma^2p\bigr),\qquad L=\frac{\sigma^2}V .
\end{equation}
This is a linear equation, in which the unknown function $L$ is bounded above and below. A solution of an equation of this form need not be continuous, because $L$ is only measurable. However, for real $z$ all positive solutions have nearly the same irregularities at small scales. If $\bar m_z$ and $\bar m_z'$ are the averages of $m_z$ over two neighboring small cylinders, then
\begin{equation}\label{eq:ideaM}
\frac{\bar m_z}{\bar m_z'}\approx\frac{M_1(z)}{M_2(z)}\qquad\text{for real }z\in\bigl[\tfrac14\am,\tfrac12\am\bigr],
\end{equation}
where the functions $M_1$ and $M_2$ are determined by $L$ and by the two cylinders, and not by the solution. The left side is analytic without zeros outside $[\am,\ap]$. The right side extends to an analytic function without zeros in a neighborhood of $[\am,\ap]$. If the two sides were equal, they would form one analytic function without zeros on the whole Riemann sphere. It would be constant, and equal to $1$ because $G_0=1$. The main point is thus to pass from~\eqref{eq:ideaM}, which is known for real $z$ only, to complex $z$. This argument is due to Rubtsov~\cite{Rubtsov2026b}. It shows that $G_z$ is H\"older continuous.

\paragraph{Comparison of two models.} We subtract the densities of $(X_t,A)$ in the two models and integrate in $x$. This gives a function $F$ with transforms $\Phi_z=\int\frac{F(t,x,da)}{a-z}$. They satisfy one linear equation for each $z$, and the equations are coupled by $V_1-V_2$. In the energy $\oint\int p\,|\Phi_z|^2/|m_z|^2\,dx\,|dz|$ over a circle around $[\am,\ap]$, the coupling contributes the integral over the circle of an analytic function of $z\notin[\am,\ap]$ with the value zero at infinity, and this integral is zero. Since $m_z$ is not differentiable, we replace it by an average, and the error is small by the regularity theorem. These two steps are also due to Rubtsov~\cite{Rubtsov2026b}.

\paragraph{A volatility that moves.} If $A$ moves, we use the value at the beginning of a window of length $h$. In the energy for the region $|x|\le R$, the window has to be shorter than $R^{-2}$. The movement of $A$ during the window is an error, which involves the difference of the densities $q_1,q_2$ of $X_t$ given the whole scenario. It is controlled by the dissipation of the second energy $\EE[\int F^2/N\,dx]$, where $F$ is now the primitive of $q_1-q_2$ and $N$ is an average of $q_2$ and $p$. This dissipation is proportional to $1-\rho^2$, which explains the assumption $|\rho|<1$ in continuous time. Figure~\ref{fig:map} shows how the statements depend on each other.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
 st/.style={draw=black!60,rounded corners=2pt,align=center,font=\footnotesize,inner sep=4pt,minimum height=9mm},
 th/.style={st,draw=oursc,line width=1.1pt,fill=oursc!6},
 ar/.style={-{Stealth[length=2mm]},black!65}]
\node[st] (dens) at (0,0) {Lemma~\ref{lem:market}\\market density};
\node[st] (lin) at (5.2,0) {Lemmas~\ref{lem:L2}--\ref{lem:contraction}\\one linear equation};
\node[st] (zero) at (10.1,0) {Lemma~\ref{lem:zerofree}\\functions without zeros};
\node[st] (inc) at (0,-2) {Lemma~\ref{lem:increments}\\increments of $A$};
\node[st] (fam) at (7.6,-2) {Proposition~\ref{prop:family}\\families of solutions};
\node[th] (reg) at (4.6,-4) {Theorem~\ref{thm:regularity}\\regularity};
\node[st] (date) at (10.1,-4) {Propositions~\ref{prop:date}, \ref{prop:period}\\regularity with dates};
\node[st] (spde) at (0,-6) {Lemma~\ref{lem:SPDE}\\equation given the scenario};
\node[st] (cond) at (5.3,-6) {Proposition~\ref{prop:conddens}\\conditional density};
\node[st] (e1) at (10.1,-6) {Proposition~\ref{prop:energy1}\\energy on the circle};
\node[st] (path) at (0,-8) {Lemma~\ref{lem:pathlaw}\\law of the paths};
\node[st] (e2) at (5.3,-8) {Lemma~\ref{lem:energy2}\\second energy};
\node[th] (cont) at (5.3,-10) {Theorem~\ref{thm:continuous}\\continuous time};
\node[th] (dat) at (10.1,-10) {Theorem~\ref{thm:dates}\\dates};
\node[th] (syn) at (7.6,-12) {Theorem~\ref{thm:synthesis}\\existence, uniqueness, stability, computation};
\node[st] (comp) at (0.9,-12) {Theorem~\ref{thm:companion}\\companion paper};
\draw[ar] (dens)--(inc); \draw[ar] (lin)--(zero); \draw[ar] (lin)--(fam); \draw[ar] (zero)--(fam);
\draw[ar] (inc)--(reg); \draw[ar] (fam)--(reg); \draw[ar] (fam)--(date); \draw[ar] (reg)--(date);
\draw[ar] (reg)--(cond); \draw[ar] (spde)--(cond); \draw[ar] (spde)--(path); \draw[ar] (cond)--(e2); \draw[ar] (spde.south east)--(e2.north west);
\draw[ar] (e1)--(e2); \draw[ar] (e1.south west)--(cont.north east); \draw[ar] (e1)--(dat); \draw[ar] (date.south east) to[out=-65,in=65,looseness=0.85] (dat.north east);
\draw[ar] (e2)--(cont); \draw[ar] (path)--(cont); \draw[ar] (path.south east) to[out=-12,in=168] (dat.west);
\draw[ar] (inc.south west) to[out=-115,in=180,looseness=1.5] (cont.west);
\draw[ar] (reg.west) to[out=-140,in=130,looseness=0.95] (cont.north west);
\draw[ar] (cont)--(syn); \draw[ar] (dat)--(syn); \draw[ar] (comp)--(syn);
\end{tikzpicture}
\caption{Structure of the proofs. Each arrow points from a statement to a step or a result whose proof uses it. Lemma~\ref{lem:market} is used in all sections from Section~\ref{sec:increments} on, except for Sections~\ref{sec:linear} and~\ref{sec:family}. Lemma~\ref{lem:BM} is used in Sections~\ref{sec:regularity}, \ref{sec:density} and~\ref{sec:proofs}, and Lemma~\ref{lem:step} in the proof of Proposition~\ref{prop:date}. The stability in Theorem~\ref{thm:synthesis}(ii) also uses Theorem~\ref{thm:regularity} and Proposition~\ref{prop:period} directly.}
\label{fig:map}
\end{figure}

\paragraph{Organization.} Section~\ref{sec:setting} contains the setting and the bounds on the market density. Section~\ref{sec:increments} controls the increments of the volatility. Sections~\ref{sec:linear} and~\ref{sec:family} treat linear equations with measurable coefficients. Section~\ref{sec:regularity} proves Theorem~\ref{thm:regularity} and its analogue for a volatility with dates. Section~\ref{sec:density} bounds the conditional density. Sections~\ref{sec:comparison} and~\ref{sec:proofs} contain the two energies and the proofs of Theorems~\ref{thm:continuous}, \ref{thm:dates} and~\ref{thm:synthesis}. Section~\ref{sec:numerics} gives an illustration, and Section~\ref{sec:open} lists open questions.

\section{Setting and market density}\label{sec:setting}

\subsection{Scenario and calibrated models}

Let $(\cG'_t)_{0\le t\le T}$ be a complete and right-continuous filtration, let $B$ be a $(\cG'_t)$-Brownian motion, and let $A$ be $(\cG'_t)$-adapted. Let $B^\perp$ be a Brownian motion that is independent of $\cG'_T$. The \emph{scenario} $\omega$ consists of $B^\perp$ and of a random element that generates $\cG'_T$. Its filtration is $\cG_t=\cG'_t\vee\sigma(B^\perp_u,u\le t)$, and
\[
W_t\defeq\rho B_t+\sqrt{1-\rho^2}\,B_t^\perp .
\]
We take the random elements in Polish spaces, so that regular conditional laws exist. If $|\rho|=1$ and (R) holds, then $(\cG'_t)$ is generated by $B$ and by a filtration $(\cH_t)$ that is independent of $B$. The $\sigma$-algebra $\cH_T$ describes the sources of noise of the volatility that are independent of $B$, and we write $\widehat\cH=\cH_T\vee\sigma(B^\perp)$. In~(R), the variable $A_k^s$ is measurable with respect to $\cG_s\vee\widehat\cH$.

This is the setting of~\cite{PortierParticle}, except that $A$ may also depend on $B^\perp$ there. If $A$ depends on $B$, on $B^\perp$ and on independent sources of noise, one may take $W$ in place of $B$, and the case $|\rho|=1$ applies. In this case the filtration is generated by $W$ and by noise that is independent of $W$. If the volatility is driven by several Brownian motions that have constant correlations with $W$, then $B$ is the normalized projection of $W$ on these Brownian motions.

\begin{definition}\label{def:calibrated}
A \emph{calibrated model} is a filtered probability space with a complete and right-continuous filtration $(\cF_t)$, a random element $\omega$ with the law of the scenario and $\cG_t\subset\cF_t$, and a continuous adapted process $X$ with $X_0=x_0$, such that
\begin{enumerate}
\item[\textup{(a)}] $\EE[\Psi(\omega)\mid\cF_t]=\EE[\Psi(\omega)\mid\cG_t]$ for every $t$ and every bounded measurable $\Psi$;
\item[\textup{(b)}] equation~\eqref{eq:model} holds with a measurable function $V$ such that $V(t,X_t)=\EE[A_t\mid X_t]$ for almost every $t$.
\end{enumerate}
\end{definition}

We write $L=\sigma^2/V$ for the square of the leverage function and $c_t=A_tL(t,X_t)$, so that $dX_t=\sqrt{c_t}\,dW_t-\frac12c_t\,dt$. Since $\am\le V\le\ap$, the process $c$ and the function $L$ lie between two positive constants. By (a), a martingale for the filtration $(\cG_t)$ is a martingale for $(\cF_t)$. In particular, the Brownian motions of the scenario are Brownian motions for $(\cF_t)$, and the conditional expectations given the ``scenario up to $s$'' in (H3) and (R) are also conditional expectations given $\cF_s$. We use two other consequences of (a).

\begin{lemma}[Brownian motions]\label{lem:BM}
In a calibrated model, $B^\perp$ is a Brownian motion for the filtration $\cF_t\vee\cG'_T$, and if $|\rho|=1$ and \textup{(R)} holds, $B$ is a Brownian motion for the filtration $\cF_t\vee\widehat\cH$. For $t\le T$ and a bounded $\cF_t$-measurable variable $\Upsilon$, $\EE[\Upsilon\mid\cG'_T]=\EE[\Upsilon\mid\cG'_t]$.
\end{lemma}
\begin{proof}
Let $s<t$, let $\theta$ be a bounded function of $(B^\perp_u-B^\perp_s)_{s\le u\le t}$, let $\Psi$ be bounded and $\cG'_T$-measurable, and let $\Upsilon$ be bounded and $\cF_s$-measurable. By (a) and by the independence of $B^\perp$ and $\cG'_T$, $\EE[\Upsilon\theta\Psi]=\EE[\Upsilon\,\EE[\theta\Psi\mid\cG_s]]=\EE[\theta]\,\EE[\Upsilon\,\EE[\Psi\mid\cG_s]]=\EE[\theta]\,\EE[\Upsilon\Psi]$. This is the first claim. The proof of the second one is the same with $B$ and $\widehat\cH$ in place of $B^\perp$ and $\cG'_T$, because the increments of $B$ after $s$ are independent of $\cG_s\vee\widehat\cH$. For the last claim, let $\Psi$ be bounded and $\cG_T'$-measurable. Since $\EE[\Psi\mid\cF_t]=\EE[\Psi\mid\cG_t]=\EE[\Psi\mid\cG'_t]$, we have $\EE[\Upsilon\Psi]=\EE[\Upsilon\,\EE[\Psi\mid\cG'_t]]=\EE[\EE[\Upsilon\mid\cG'_t]\Psi]$.
\end{proof}

The law of $X_t$ is that of the market. Indeed, $\EE[c_t\mid X_t]=\sigma^2(t,X_t)$, and It\^o's formula shows that the law of $X_t$ is a solution of
\begin{equation}\label{eq:FP}
\partial_tp=\frac12(\partial_{xx}+\partial_x)(\sigma^2p),\qquad p(t,x)\,dx\to\delta_{x_0}\quad(t\to0).
\end{equation}
This equation has only one solution among the weakly continuous flows of probability measures, because the backward equation with the same H\"older continuous coefficients has classical solutions for smooth terminal values~\cite[Chapter~1]{Friedman1964}. Hence $X_t$ has the density $p(t,\cdot)$ of the local volatility model, for every calibrated model and every $t>0$.

\subsection{The market density}\label{ssec:market}

Throughout the paper, $C$ and $c$ are positive constants that may change from line to line. They depend only on $T$, on $x_0$, on the constants in the assumptions, on $\rho$, on the lower bound $t_*>0$ of the times under consideration and, for a volatility with dates, on the grid. Table~\ref{tab:notation} lists the main symbols. The parabolic distance of $(t,x)$ and $(t',x')$ is $|x-x'|+|t-t'|^{1/2}$. We use the kernels
\[
\kappa(x)=\frac1{\pi\cosh x},\qquad\kappa_\delta(x)=\delta^{-1}\kappa(x/\delta).
\]

\begin{lemma}[Market density]\label{lem:market}
Let $t_*\in\oointerval0T$. There are $\alpha_1\in\ocinterval01$, $c$ and $C$ such that, for $s,t\in[t_*,T]$ and $x,y\in\R$,
\begin{gather}
C^{-1}e^{-Cx^2}\le p(t,x)\le C,\label{eq:p1}\\
p(s,y)\le C\,p(t,x)\,\exp\bigl(C(1+|x|)|x-y|+C(1+|x|)^2|t-s|\bigr),\label{eq:p2}\\
|\log p(t,x)-\log p(s,y)|\le C\Bigl(\frac{|x-y|+|t-s|^{1/2}}{\ell(x)}\Bigr)^{\alpha_1}\quad\text{if }|x-y|+|t-s|^{1/2}\le\ell(x).\label{eq:p3}
\end{gather}
Moreover, $C^{-1}p(t,x)\le(\kappa_\delta*p(t,\cdot))(x)\le C\,p(t,x)$ if $\delta\le c\,\ell(x)$.
\end{lemma}

The difficulty is~\eqref{eq:p2}, which compares $p$ at two times in both directions and at large prices. The usual Harnack inequality only gives $p(s,y)\le Cp(t,x)$ for $s<t$, and the two bounds in~\eqref{eq:p1} are far apart if $|x|$ is large. We show that a path that ends in $x$ does not arrive with a speed much larger than $1+|x|$.

\begin{table}[t]
\centering\small
\caption{Notation. The last column gives the place of the definition.}
\label{tab:notation}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{3.3cm}>{\raggedright\arraybackslash}Xl@{}}
\toprule
Symbol & Meaning & \\
\midrule
$X$, $A$, $V$, $\sigma$ & log price, squared volatility, $\EE[A_t\mid X_t=x]$, local volatility & \eqref{eq:model}\\
$L$, $c_t$ & squared leverage $\sigma^2/V$, and $A_tL(t,X_t)$ & Section~\ref{sec:setting}\\
$\cG'_t\subset\cG_t\subset\cF_t$ & information from the volatility, the scenario, the model & Section~\ref{sec:setting}\\
$p(t,x)$, $\ell(x)$ & market density, and the scale $1/(1+|x|)$ on which it changes & Section~\ref{ssec:market}\\
$\kappa_\delta$ & kernel $\delta^{-1}\kappa(\cdot/\delta)$ with $\kappa=1/(\pi\cosh)$ & Section~\ref{ssec:market}\\
$\varphi_z(a)$, $G_z$, $m_z$ & $\frac a{a-z}$, its conditional mean given $X_t$, and $p$ times this mean for a frozen volatility & Section~\ref{sec:regularity}\\
$q(t,x)$ & density of $X_t$ given the volatility & Lemma~\ref{lem:SPDE}\\
$\Phi_z$, $F$ & primitives of the difference of two models & Section~\ref{sec:comparison}\\
$E,\cD$ and $e,D$ & energies on the circle and given the scenario, with their dissipations & Section~\ref{sec:comparison}\\
$\mathfrak d$, $\eta$ & effect of the movement of $A$ in a window, and a bound for it & Section~\ref{sec:comparison}\\
$\fint\,\cdot\,|dz|$ & mean over the circle $\cC$ around $[\am,\ap]$ & Section~\ref{ssec:circle}\\
$\eps$, $\epsilon$ & small parameter (spacing of a grid, width of a kernel), and error of a normalized family & \\
$R$, $\nu$, $h$ & region $|x|\le R$, size of the averages relative to $\ell$, length of a window & Section~\ref{sec:comparison}\\
\bottomrule
\end{tabularx}
\end{table}

Let $X$ be the local volatility model $dX_t=\sigma(t,X_t)\,dW_t-\frac12\sigma^2(t,X_t)\,dt$, and let $\Gamma(s,y;t,x)$ be its transition density. Since $\sigma$ is H\"older continuous and bounded away from zero, the parametrix method~\cite[Chapter~1]{Friedman1964} and a chain of short steps give
\begin{equation}\label{eq:aronson}
\frac{C^{-1}}{\sqrt{t-s}}\,e^{-C|x-y|^2/(t-s)}\le\Gamma(s,y;t,x)\le\frac C{\sqrt{t-s}}\,e^{-c|x-y|^2/(t-s)}\qquad(0\le s<t\le T).
\end{equation}
Let $\alpha_0\in\ocinterval01$ be the H\"older exponent of $\sigma$.

\begin{lemma}[Speed of arrival]\label{lem:speed}
Let $t\in[t_*,T]$, $x\in\R$ and $h=c\,\ell(x)^2$ with a small constant $c$. Then $\EE\bigl[|X_{t-h}-x|^2\mid X_t=x\bigr]\le C\,h$.
\end{lemma}
\begin{proof}
Let $\mathrm P^x$ and $\mathrm E^x$ refer to the law of $X$ given $X_t=x$. Let $\mathsf d(y)=\bigl|\int_y^x\frac{dv}{\sigma(t,v)}\bigr|$, which is comparable to $|x-y|$, and let $\mathsf v(\tau)=\tau^{-2}\,\mathrm E^x[\mathsf d(X_{t-\tau})^2]$. We compare $\mathsf v(\tau/2)$ with $\mathsf v(\tau)$ for $\tau\le\tau_0$, where $\tau_0\le t_*/2$ is small. Let $\eps=\tau^{\alpha_0/2}$.

\textit{Step 1: a process that is almost a Brownian motion.} Let $\tilde\sigma$ be the convolution of $\sigma(t,\cdot)$ with a smooth probability density of width $\sqrt\tau$, and let $\phi(y)=\int_x^y\frac{dv}{\tilde\sigma(v)}$ and $Y=\phi(X)$. Then $|\sigma(s,\cdot)-\tilde\sigma|\le C\eps$ for $s\in[t-\tau,t]$, and $|\tilde\sigma'|\le C\eps\tau^{-1/2}$. Hence
\[
dY_s=\frac{\sigma(s,X_s)}{\tilde\sigma(X_s)}\,dW_s+\mathsf b_s\,ds,\qquad\Bigl|\frac{\sigma(s,X_s)}{\tilde\sigma(X_s)}-1\Bigr|\le C\eps,\qquad\int_{t-\tau}^t|\mathsf b_s|\,ds\le C\eps\sqrt\tau ,
\]
and $\bigl||\phi(y)|-\mathsf d(y)\bigr|\le C\eps\,\mathsf d(y)$.

\textit{Step 2: sharp bounds.} Let $u\in\{t-\tau,t-\frac\tau2\}$, $\vartheta=t-u$, $z\in\R$ and $n=\mathsf d(z)^2/\vartheta$. We claim that
\begin{equation}\label{eq:sharp}
\Bigl|\log\bigl(\sqrt\vartheta\;\Gamma(u,z;t,x)\bigr)+\frac n2\Bigr|\le C\bigl(\eps n+\log(2+n)\bigr).
\end{equation}
Let $\theta=\vartheta/(2+n)$. By~\eqref{eq:aronson}, $\Gamma(u,z;t,x)=\EE_{u,z}[\Gamma(t-\theta,X_{t-\theta};t,x)]$ lies between
\[
\frac c{\sqrt\theta}\,\PP_{u,z}\bigl(|Y_{t-\theta}|\le\sqrt\theta\bigr)\qquad\text{and}\qquad\frac C{\sqrt\theta}\,\EE_{u,z}\bigl[e^{-c|Y_{t-\theta}|^2/\theta}\bigr].
\]
For the upper bound, the exponential martingale inequality gives
\begin{equation}\label{eq:Ytail}
\PP_{u,z}(|Y_s-Y_u|\ge\lambda)\le2\exp\Bigl(-\frac{(\lambda-C\eps\sqrt\tau)_+^2}{2(1+C\eps)(s-u)}\Bigr).
\end{equation}
If $|Y_{t-\theta}|\le k\sqrt\theta$, then $|Y_{t-\theta}-Y_u|\ge|\phi(z)|-k\sqrt\theta$. Since $|\phi(z)|\sqrt\theta\le C\vartheta$, the probability of this event is at most $\exp(-\frac n2+C(\eps n+k+1))$, and we sum over $k$ with the weights $e^{-ck^2}$.

For the lower bound, let $v=-\phi(z)/(\vartheta-\theta)$ and let $\mathrm Q$ be the measure under which $dW^{\mathrm Q}=dW-\mathsf g_s\,ds$ is the increment of a Brownian motion on $[u,t-\theta]$, with $\mathsf g_s=v\,\tilde\sigma(X_s)/\sigma(s,X_s)$. Under $\mathrm Q$, the process $\widetilde Y_s=Y_s-\phi(z)-v(s-u)$ starts at $0$, has no drift except $\mathsf b$, and has a diffusion coefficient between $\frac12$ and $2$. Moreover $\widetilde Y_{t-\theta}=Y_{t-\theta}$. We divide $[u,t-\theta]$ into intervals whose lengths decrease geometrically from the order of $\vartheta$ to the order of $\theta$. In an interval of length $\varrho^2$, the process passes from $[-\varrho,\varrho]$ to $[-\frac\varrho2,\frac\varrho2]$ with a probability of at least $c$, as Girsanov's theorem shows with an additional drift towards $0$. Hence $\mathrm Q(|Y_{t-\theta}|\le\sqrt\theta)\ge c\,(2+n)^{-C}$. On this event,
\begin{gather*}
\int\mathsf g\,dW^{\mathrm Q}=v\int\frac\sigma{\tilde\sigma}\,dW^{\mathrm Q}+v\int\Bigl(\frac{\tilde\sigma}\sigma-\frac\sigma{\tilde\sigma}\Bigr)dW^{\mathrm Q},\\
\Bigl|v\int\frac\sigma{\tilde\sigma}\,dW^{\mathrm Q}\Bigr|=\Bigl|v\Bigl(Y_{t-\theta}-\int\mathsf b\,ds\Bigr)\Bigr|\le C(1+\eps\sqrt n).
\end{gather*}
The second term of the first line has a quadratic variation of at most $C\eps^2n$. Its absolute value is at most $C(\eps n+\log(2+n))$, except for an event whose probability is smaller than half of the previous lower bound. Finally, $\int\mathsf g^2\,ds\le(1+C\eps)\frac{\phi(z)^2}{\vartheta-\theta}\le n+C(\eps n+1)$. Since $d\PP/d\mathrm Q=\exp(-\int\mathsf g\,dW^{\mathrm Q}-\frac12\int\mathsf g^2ds)$, \eqref{eq:sharp} follows.

\textit{Step 3: one dyadic step.} Let $X_{t-\tau}=y$ and, without loss of generality, $\phi(y)=-\mathsf r$ with $\mathsf r\ge0$. Let $\mathsf n=\mathsf r^2/\tau$ and $t'=t-\frac\tau2$. We divide the line into intervals of length $\sqrt{\tau/(2+\mathsf n)}$. For an interval $I$ with the center $-g$,
\[
\mathrm P^x(Y_{t'}\in I\mid X_{t-\tau}=y)=\frac{\EE_{t-\tau,y}\bigl[\ind_{\{Y_{t'}\in I\}}\,\Gamma(t',X_{t'};t,x)\bigr]}{\Gamma(t-\tau,y;t,x)} .
\]
By~\eqref{eq:Ytail} and~\eqref{eq:sharp}, the exponent of the numerator is $-\frac{(\mathsf r-g)^2+g^2}\tau=-\frac{\mathsf r^2}{2\tau}-\frac{2(g-\mathsf r/2)^2}\tau$ up to errors, and that of the denominator is $-\frac{\mathsf r^2}{2\tau}$. We use one half of the square $\frac{2(g-\mathsf r/2)^2}\tau$ to absorb the errors that depend on $g$ and obtain the bound $\exp\bigl(-\frac{(g-\mathsf r/2)^2}\tau+C(\eps\mathsf n+\log(2+\mathsf n))\bigr)$. Therefore, for every $\eta\in\oointerval01$,
\[
\mathrm E^x\bigl[(Y_{t'}+\tfrac{\mathsf r}2)^2\mid X_{t-\tau}=y\bigr]\le C\tau\bigl(1+\eps\mathsf n+\log(2+\mathsf n)\bigr)\le C(\eps+\eta)\mathsf r^2+C\tau\log\frac e\eta .
\]
With $(a+b)^2\le(1+\lambda)a^2+(1+\lambda^{-1})b^2$ and $\lambda=(\eps+\eta)^{1/2}$ we conclude that
\begin{equation}\label{eq:speedstep}
\mathsf v(\tau/2)\le\bigl(1+C(\eps+\eta)^{1/2}\bigr)\,\mathsf v(\tau)+\frac C\tau\,\eta^{-1/2}\log\frac e\eta .
\end{equation}

\textit{Step 4: all scales.} Let $\tau=2^ih$ with $1\le i\le i_0$, where $2^{i_0}h\in\ocinterval{\tau_0/2}{\tau_0}$, and choose $\eta=2^{-i/2}$. The product of the factors in~\eqref{eq:speedstep} is bounded, since $\eps=(2^ih)^{\alpha_0/2}$, and the sum of the last terms is at most $\frac Ch\sum_i2^{-i}\,2^{i/4}(1+i)\le\frac Ch$. By~\eqref{eq:aronson}, $\mathsf v(2^{i_0}h)\le C(1+|x|)^2\le\frac Ch$. Hence $\mathsf v(h)\le\frac Ch$, which is the claim.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:p1} and~\eqref{eq:p2}]
The first claim is~\eqref{eq:aronson} with $s=0$. Let $h=c\,\ell(x)^2$ be as in Lemma~\ref{lem:speed}, $|x'-x|\le\ell(x)$ and $|t'-t|\le\frac h2$. By Lemma~\ref{lem:speed}, $|X_{t-h}-x|\le C\sqrt h$ with a probability of at least $\frac12$ given $X_t=x$. By~\eqref{eq:aronson},
\begin{align*}
p(t,x)&\le2\int_{|y-x|\le C\sqrt h}p(t-h,y)\,\Gamma(t-h,y;t,x)\,dy\\
&\le C\int_{|y-x|\le C\sqrt h}p(t-h,y)\,\Gamma(t-h,y;t',x')\,dy\le C\,p(t',x').
\end{align*}
If $|y|\le2(1+|x|)$, we connect $(t,x)$ and $(s,y)$ by at most $C(1+(1+|x|)|x-y|+(1+|x|)^2|t-s|)$ such steps, and~\eqref{eq:p2} follows. If $|y|>2(1+|x|)$, then $|x-y|\ge1+|x|$, and~\eqref{eq:p2} follows from~\eqref{eq:p1}.
\end{proof}

The next lemma replaces the diffusion coefficient by its value at the beginning of a short time interval. We also use it in Section~\ref{sec:regularity}.

\begin{lemma}[One Gaussian step]\label{lem:step}
Let $X$ be a process with $dX_u=\sqrt{c_u}\,dW_u-\frac12c_u\,du$, where $W$ is a Brownian motion for a filtration $(\cF_u)$ and the adapted process $c$ lies between two positive constants, and let $X_u$ have the density $p(u,\cdot)$. Let $t\ge t_*$, $x\in\R$, $h\le c\,\ell(x)^2$ with a small constant $c\le\frac12t_*$, $s=t-h$ and $\widehat X=X_s+\sqrt{c_s}\,(W_t-W_s)$. Suppose that, for some $\alpha'\in\ocinterval01$,
\[
\EE\bigl[|X_t-\widehat X|^2\mid\cF_s\bigr]\le C\,h\,\Bigl(\frac{\sqrt h}{\ell(X_s)}\Bigr)^{2\alpha'} .
\]
Then, for $0<\varrho\le\sqrt h$,
\begin{equation}\label{eq:hat}
\EE\bigl[|\kappa_\varrho(X_t-x)-\kappa_\varrho(\widehat X-x)|\bigr]\le C\,\frac h{\varrho^2}\Bigl(\frac{\sqrt h}{\ell(x)}\Bigr)^{\alpha'}p(t,x).
\end{equation}
\end{lemma}
\begin{proof}
The kernel satisfies
\[
|\kappa_\varrho(u)-\kappa_\varrho(u')|\le C\,\frac{|u-u'|}\varrho\,\bigl(\kappa_\varrho(u)+\kappa_\varrho(u')\bigr),\qquad\EE[\kappa_\varrho(X_t-x)^2\mid\cF_s]\le C\varrho^{-2}e^{-|X_s-x|/\sqrt h},
\]
and the last inequality holds for $\widehat X$ too. Since $\ell(X_s)^{-1}\le\ell(x)^{-1}(1+|X_s-x|)$, the Cauchy--Schwarz inequality gives
\[
\EE\bigl[|\kappa_\varrho(X_t-x)-\kappa_\varrho(\widehat X-x)|\mid\cF_s\bigr]\le C\,\frac{\sqrt h}{\varrho^2}\Bigl(\frac{\sqrt h}{\ell(x)}\Bigr)^{\alpha'}e^{-|X_s-x|/(4\sqrt h)} .
\]
We integrate over the law of $X_s$. By~\eqref{eq:p2} and $\sqrt h\le c\,\ell(x)$, the integral of the last factor is at most $C\sqrt h\,p(t,x)$.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:p3} and of the last claim of Lemma~\ref{lem:market}]
\textit{Space.} In the local volatility model, $c_u=\sigma^2(u,X_u)$, and the assumption of Lemma~\ref{lem:step} holds with $\alpha'=\alpha_0$. The density $\widehat\Gamma(y)=\int p(s,y')\,\gamma(y-y')\,dy'$ of $\widehat X$, where $\gamma$ is the centered Gaussian density with the variance $\sigma^2(s,y')h$, satisfies by~\eqref{eq:p2}
\[
|\widehat\Gamma'(y)|\le\frac C{\sqrt h}\,p(t,x)\,e^{C|y-x|/\ell(x)} .
\]
Let $\varrho=\sqrt h\,(\sqrt h/\ell(x))^{\alpha_0/4}$, $\varrho'\in[\frac\varrho2,\varrho]$ and $|x'-x|\le4\varrho$. By~\eqref{eq:hat},
\[
\bigl|(\kappa_{\varrho'}*p(t,\cdot))(x')-\widehat\Gamma(x)\bigr|\le C\,p(t,x)\Bigl(\frac h{\varrho^2}\Bigl(\frac{\sqrt h}{\ell(x)}\Bigr)^{\alpha_0}+\frac\varrho{\sqrt h}\Bigr)\le C\,p(t,x)\Bigl(\frac\varrho{\ell(x)}\Bigr)^{\alpha_2}
\]
for some $\alpha_2>0$. Hence two averages of $p(t,\cdot)$ on the scales $\varrho$ and $\frac\varrho2$ around $x'$ differ by at most the right side, and so do the averages around $x$ and $x'$. We sum over $\varrho\,2^{-j}$ and obtain $|p(t,x)-p(t,x')|\le Cp(t,x)(|x-x'|/\ell(x))^{\alpha_2}$ for $|x-x'|\le\ell(x)$. Together with~\eqref{eq:p2}, this gives $|(\kappa_\delta*p)/p-1|\le C(\delta/\ell(x))^{\alpha_2}$ at $(t,x)$ for $\delta\le c\,\ell(x)$, and the last claim.

\textit{Time.} Since $|\kappa'|+|\kappa''|\le C\kappa$, \eqref{eq:FP} gives $|\partial_t(\kappa_\delta*p)|\le C\delta^{-2}\,\kappa_\delta*p$ for $\delta\le1$. Therefore, for $\delta\le c\,\ell(x)$,
\[
|\log p(t,x)-\log p(s,x)|\le C\Bigl(\frac\delta{\ell(x)}\Bigr)^{\alpha_2}+C\,\frac{|t-s|}{\delta^2}.
\]
With $\delta=c\,(\ell(x)|t-s|^{1/2})^{1/2}$ this is at most $C(|t-s|^{1/2}/\ell(x))^{\alpha_2/2}$ if $|t-s|^{1/2}\le\ell(x)$, which proves~\eqref{eq:p3}.
\end{proof}

\subsection{Examples}\label{ssec:examples}

\begin{proof}[Proof of Proposition~\ref{prop:examples}]
(a) Let $\mathsf A$ be the variance of the Heston model. Then $\EE[|\mathsf A_t-\mathsf A_s|^2\mid\cG'_s]\le C(1+\mathsf A_s^2)(t-s)$. If $\mathsf A_s\le2\ap$, this gives the bound for $\Delta_{s,t}=|A_t-A_s|$, since $\mathsf c$ is a contraction. If $\mathsf A_s>2\ap$, then $A_t\ne A_s$ only if $\mathsf A_t\le\mathsf A_s/2$, and by Chebyshev's inequality this has a conditional probability of at most $C(1+\mathsf A_s^2)\mathsf A_s^{-2}(t-s)\le C(t-s)$. The same proof applies to the square of the volatility in the SABR model.

(b), (c) Here $\mathsf A_t=\xi(t)\exp(\sum_j\beta_jY_t^j-\frac12\vartheta(t))$ with the forward variance curve $\xi$, kernels $K_j(u)=e^{-k_ju}$ or $K(u)=u^{H_0-1/2}$, and the variance $\vartheta(t)$ of the sum. The functions $\xi>0$ and $\vartheta$ are H\"older continuous, and $y\mapsto\mathsf c(e^y)$ is Lipschitz continuous. Let $H\le\frac12$ be the minimum of $\frac12$, of $H_0$ in the case~(c), and of the H\"older exponents of $\xi$ and $\vartheta$. Then~\eqref{eq:H3} holds with a deterministic $\Delta_{s,t}=C(t-s)^H$ and $|K_j(u)|+u|K'_j(u)|\le Cu^{H-1/2}$. For initial values of the factors that are not zero, $\Delta_{s,t}$ also contains a deterministic Lipschitz function.

(d) The probability of a jump in $[s,t]$ is at most $C(t-s)$.

(e) Let $K(u)=u^{H_0-1/2}$ and let $H$ be the minimum of $\frac12$, $H_0$ and the H\"older exponent of $\xi$. Since $b$ is bounded, the integral with $du$ changes between $s$ and $t$ by at most $C\int_0^{t-s}|K|\,du+C\int_0^s|K(t-u)-K(s-u)|\,du\le C(t-s)^{H}$. This term and $\xi$ are parts of $\Delta_{s,t}$, and the integral with $dB_u$ is a process $Y^j$ with the integrand $g(\mathsf A_u)$.
\end{proof}

Let us check (R) for the values $A_k=A_{t_k}$ of these processes. In the cases (a) to~(d), the process $\mathsf A$ is a function of Brownian motions with constant correlations and of a Markov chain, and we take the filtration that they generate. This is clear for the explicit formulas of the SABR and Bergomi models, and it is the theorem of Yamada and Watanabe for the Heston model. The part of the Brownian motions that is orthogonal to $B$ is independent of $B$. A Markov chain and a Brownian motion for the same filtration are independent. In the case~(e) with Lipschitz continuous $b$ and $g$, the Volterra equation has a unique solution by Picard's iteration, because its kernel is square integrable. This solution is a function of $B$, and the first part of (R) holds. For a discontinuous $g$ it can fail. An example is Tanaka's equation $d\mathsf A=\zeta\operatorname{sign}(\mathsf A-\xi_0)\,dB$ with $\mathsf A_0=\xi_0$, whose solutions are not functions of $B$ and of independent noise.

For the second part of (R), in the cases (a) and (d) we take $A_k^s=A_s$. In the cases (b), (c) and (e), $A_{t_k}=\mathsf c(f(Y_{t_k}))$ with a Lipschitz continuous function $\mathsf c\circ f$, and we replace $Y^j_{t_k}$ by $\int_0^sK_j(t_k-u)g_j(u)\,dB^j_u$, and in (e) also the integral with $du$ by its part on $[0,s]$. The difference has a conditional second moment of at most $C(t_k-s)^{2H}$ given $\cG_s$.

\begin{remark}[Deterministic factors]
If $A_t=\eta(t)A_k$ on $[t_k,t_{k+1}[$ with a deterministic function $\eta$ between two positive constants, then $\eta$ cancels in $A_t/V(t,X_t)$, and Theorem~\ref{thm:dates} applies. In particular, the volatility may follow the forward variance curve between the dates.
\end{remark}

\section{Increments of the volatility near a given price}\label{sec:increments}

The conditional law of $A_t$ given $X_t=x$ changes for two reasons, because the price moves and because $A$ moves. The next lemma controls the second effect. Its difficulty is that the event $\{X_t\approx x\}$ has a small probability if $|x|$ is large, and that the increment of $A$ may be correlated with this event.

\begin{lemma}[Increments of $A$]\label{lem:increments}
Assume \textup{(H1)}, \textup{(H2)} and \textup{(H3)}, and let $0<H'<\min(H,\frac12)$. There is $C$ such that, in every calibrated model,
\begin{equation}\label{eq:increments}
\EE\bigl[|A_t-A_s|^2\,\ind_{\{|X_t-x|\le l\}}\bigr]\le C\,h^{2H'}\,l\,p(t,x)
\end{equation}
for $t_*\le s\le t\le T$, $t-s\le h\le\frac12$, $x\in\R$ and $l>0$ such that $h(1+|x|)^2\le1$ and $\sqrt h\le l\le\ell(x)$.
\end{lemma}
\begin{proof}
Let $\mathsf X=\{|X_t-x|\le l\}$ be the event in~\eqref{eq:increments}. The process $c$ is bounded, so for $a\le t$,
\begin{equation}\label{eq:Xtail}
\PP(\mathsf X\mid\cF_a)\le C\exp\Bigl(-c\,\frac{(|X_a-x|-l)_+^2}{t-a}\Bigr),
\end{equation}
because $t-a\le C$ and the drift is bounded. By~\eqref{eq:p2}, $\PP(\mathsf X)\le C\,l\,p(t,x)$. This proves~\eqref{eq:increments} if $h\ge\frac{t_*}2$, and we assume that $h<\frac{t_*}2$.

\textit{Step 1: decomposition.} Let $Y=Y^j$, $K=K_j$ and $g=g_j$ belong to one of the terms in~\eqref{eq:H3}. We write $B$ for $B^j$, which is a Brownian motion for $(\cF_u)$. Then
\[
Y_t-Y_s=\int_s^tK(t-u)g(u)\,dB_u+\sum_{i\ge0}\xi_i,\qquad\xi_i=\int_{I_i}\bigl(K(t-u)-K(s-u)\bigr)g(u)\,dB_u,
\]
where $I_0=[s-h,s]$ and $I_i=[s-2^ih,s-2^{i-1}h]$ for $i\ge1$, as long as $s-2^ih\ge t_*/2$. The last interval is $I_{i_*}=[0,s-2^{i_*-1}h]$. Its length is at most $T$ and its distance to $s$ is at least $t_*/8$. Since $g$ is bounded, the assumptions on $K$ bound the quadratic variation of the stochastic integral $\xi_i$:
\begin{equation}\label{eq:var}
\int_{I_i}\bigl(K(t-u)-K(s-u)\bigr)^2g(u)^2\,du\le C\,k_i^2,\qquad k_i^2=h^{2H}\,2^{i(2H-2)}\ \ (i<i_*),\qquad k_{i_*}^2=h^2 .
\end{equation}
Since $A$ is bounded, $|A_t-A_s|\le C\min(1,\Delta)+C\sum_{j,i}|\xi_i^j|$, where $\Delta$ is the sum of $\Delta_{s,t}$ and of the absolute values of the integrals over $[s,t]$, and $\EE[\Delta^2\mid\cF_s]\le Ch^{2H}$.

\textit{Step 2: the new increment.} By H\"older's inequality given $\cF_s$ with the exponent $H/H'>1$ and by~\eqref{eq:Xtail},
\[
\EE[\min(1,\Delta^2)\ind_{\mathsf X}\mid\cF_s]\le C\,h^{2H'}\,\PP(\mathsf X\mid\cF_s)^{1-H'/H}\le C\,h^{2H'}\exp\Bigl(-c\,\frac{(|X_s-x|-l)_+^2}h\Bigr).
\]
We integrate with respect to the density of $X_s$. By~\eqref{eq:p2}, and since $(1+|x|)\sqrt h\le1$ and $(1+|x|)l\le1$, the integral of the last factor is at most $C(l+\sqrt h)p(t,x)\le C\,l\,p(t,x)$.

\textit{Step 3: the increments known from the past.} Let $i<i_*$ and $a=s-2^ih$. By~\eqref{eq:var} and the exponential martingale inequality, $\PP(|\xi_i|\ge\lambda\mid\cF_a)\le2e^{-c\lambda^2/k_i^2}$ for $\lambda\ge0$. Hence $\EE[|\xi_i|^{2n}\mid\cF_a]^{1/n}\le Cn\,k_i^2$ for every real $n\ge1$. Let $P_a=\PP(\mathsf X\mid\cF_a)$. With $n=1+\log(e/P_a)$, H\"older's inequality gives
\begin{equation}\label{eq:entropy}
\EE[\xi_i^2\,\ind_{\mathsf X}\mid\cF_a]\le C\,k_i^2\,P_a\log\frac e{P_a}.
\end{equation}
Let $h_i=2^ih$ and $\Lambda_i=\log\frac1h+h_i(1+|x|)^2$, and let $b\ge1$. On the event $\{P_a\ge e^{-b\Lambda_i}\}$ the logarithm is at most $Cb\Lambda_i$, and the expectation of $P_a$ is $\PP(\mathsf X)$. On the complement, $P_a\log\frac e{P_a}\le CP_a^{1/2}\le Ce^{-b\Lambda_i/4}P_a^{1/4}$. We use~\eqref{eq:Xtail} with $t-a\le2^{i+1}h$ and~\eqref{eq:p2}:
\begin{align*}
\EE\bigl[P_a^{1/4}\bigr]&\le C\,p(t,x)\int\exp\Bigl(-c\,\frac{(|y-x|-l)_+^2}{h_i}+C(1+|x|)|y-x|+C(1+|x|)^2h_i\Bigr)dy\\
&\le C\,p(t,x)\,e^{C\Lambda_i}.
\end{align*}
If $b$ is a large constant, then $e^{-b\Lambda_i/4+C\Lambda_i}\le h\le l$. We have proved
\[
\EE[\xi_i^2\ind_{\mathsf X}]\le C\,k_i^2\,\Lambda_i\;l\,p(t,x).
\]
Since $h(1+|x|)^2\le1$, $k_i^2\Lambda_i\le C\,h^{2H}\bigl(2^{i(2H-2)}\log\tfrac1h+2^{i(2H-1)}\bigr)$. There are at most $C\log\frac1h$ values of $i$, and $2^ih\le T$. Hence $\sum_i(k_i^2\Lambda_i)^{1/2}\le Ch^{H'}$, and Minkowski's inequality gives~\eqref{eq:increments} for the sum over $i<i_*$.

\textit{Step 4: the distant past.} For $i=i_*$ we use~\eqref{eq:entropy} with $a=0$ and $P_a=\PP(\mathsf X)$. The function $P\mapsto P\log\frac eP$ is increasing on $[0,1]$, $\PP(\mathsf X)\le C\,l\,p(t,x)$ and $p(t,x)\ge C^{-1}e^{-Cx^2}$. Therefore $\EE[\xi_{i_*}^2\ind_{\mathsf X}]\le Ch^2(\log\frac1h+1+x^2)\,l\,p(t,x)$, which is at most $Ch^{2H'}\,l\,p(t,x)$ because $h(1+|x|)^2\le1$ and $H'<\frac12$.
\end{proof}

The factor $\Lambda_i$ contains $(1+|x|)^2$. If one used~\eqref{eq:entropy} for the whole past at once, then this factor would be multiplied by $h^{2H}$, and the product would be unbounded in the region $|x|\approx h^{-1/2}$ for $H<\frac12$. The decomposition of the past into dyadic intervals gives the additional factor $h_i$.

\section{One linear equation with a measurable coefficient}\label{sec:linear}

In this section, $\zeta\in\mathbb C$ is a parameter, and $\beta:\R^2\to\R$ is measurable with $\underline\beta\le\beta\le\underline\beta^{-1}$ for a constant $\underline\beta\in\oointerval01$. We consider the backward equation
\begin{equation}\label{eq:back}
-\partial_sv=\frac12\,\zeta\beta\,\partial_{yy}v+\psi\quad\text{on }]\underline s,0[\,\times\R,\qquad v(0,\cdot)=v_0 .
\end{equation}
Sections~\ref{sec:linear} and~\ref{sec:family} follow~\cite[Section~5]{Rubtsov2026b}. Constants depend only on $\underline\beta$, on $\am$ and on $\ap$.

\subsection{Mean square estimates}

\begin{lemma}\label{lem:L2}
Let $\operatorname{Re}\zeta\ge\zeta_0>0$ and $|\zeta|\le\zeta_1$, and let $v_0\in H^1(\R)$ and $\psi\in L^2$ be complex valued.
\begin{enumerate}
\item[\textup{(a)}] Equation~\eqref{eq:back} has a unique solution $v\in C([\underline s,0];H^1)$ with $\partial_sv,\partial_{yy}v\in L^2$.
\item[\textup{(b)}] Let $\phi>0$ be a function with $|\phi'|\le k\,\phi$. With a constant that depends on $\zeta_0,\zeta_1,k$ and $\underline s$, and that does not depend on $\underline s$ if $\phi=1$,
\begin{equation}\label{eq:L2}
\sup_s\int\phi\,|\partial_yv(s)|^2dy+\iint\phi\,\bigl(|\partial_{yy}v|^2+|\partial_sv|^2\bigr)\le C\Bigl(\int\phi\,|v_0'|^2+\iint\phi\,|\psi|^2\Bigr).
\end{equation}
\item[\textup{(c)}] Let $\psi=0$ on $]s,s+\varrho^2[$ and $|\phi'|\le k\,\phi/\varrho$. Then
\begin{equation}\label{eq:gradv}
\varrho\int\phi\,|\partial_yv(s)|^2dy\le C\varrho^{-3}\int_s^{s+\varrho^2}\!\!\int\phi\,|v|^2\,dy\,d\tau .
\end{equation}
\item[\textup{(d)}] If $\beta_n\to\beta$ almost everywhere with the same bounds, then the solutions converge in the norms of~\eqref{eq:L2}. The solution is an analytic function of $\zeta$ in these norms.
\end{enumerate}
\end{lemma}
\begin{proof}
We multiply~\eqref{eq:back} by $\phi\,\partial_{yy}\bar v$ and take the real part. An integration by parts gives
\begin{equation}\label{eq:L2id}
\frac12\frac d{ds}\int\phi|\partial_yv|^2=\frac{\operatorname{Re}\zeta}2\int\phi\beta|\partial_{yy}v|^2+\operatorname{Re}\int\phi\,\psi\,\partial_{yy}\bar v-\operatorname{Re}\int\phi'\,\partial_sv\,\partial_y\bar v .
\end{equation}
Since $|\partial_sv|\le C(|\partial_{yy}v|+|\psi|)$, Young's inequality and Gronwall's lemma give~\eqref{eq:L2}. One first replaces $\phi$ by $\phi/(1+\phi/n)$, so that all integrals are finite. For smooth $\beta$, existence is classical. For measurable $\beta$ we take smooth $\beta_n\to\beta$. The difference $v_n-v_{n'}$ has the source $\frac12\zeta(\beta_n-\beta_{n'})\partial_{yy}v_{n'}$, and weak limits of the $v_n$ solve~\eqref{eq:back}. For such a limit $v$, the source $\frac12\zeta(\beta_n-\beta)\partial_{yy}v$ of $v_n-v$ tends to $0$ by dominated convergence, which also proves (d) for sequences. For the analyticity, let $\mathcal R w$ solve~\eqref{eq:back} for zero terminal values and the source $\frac12\beta\,\partial_{yy}w$. Then $v^{\zeta+\epsilon}=\sum_{j\ge0}\epsilon^j\mathcal R^jv^\zeta$ for small $|\epsilon|$.

For (c), let $\eta(\tau)=1-(\tau-s)/\varrho^2$. We multiply~\eqref{eq:L2id} by $\eta^2$ and integrate. With $c>0$ depending on $\zeta_0$ and $\underline\beta$,
\[
\int\phi|\partial_yv(s)|^2+c\iint\eta^2\phi|\partial_{yy}v|^2\le C\varrho^{-2}\iint\eta\,\phi|\partial_yv|^2+C\varrho^{-1}\iint\eta^2\phi|\partial_{yy}v||\partial_yv| .
\]
Moreover $\int\phi|\partial_yv|^2\le2\int\phi|v||\partial_{yy}v|+C\varrho^{-2}\int\phi|v|^2$. We use Young's inequality twice, absorb the terms with $\partial_{yy}v$ and multiply by $\varrho$.
\end{proof}

\subsection{Positive solutions}

Let now $\zeta=b>0$ be real, and let $b\beta$ be smooth with values in $[\underline\beta,\underline\beta^{-1}]$. The objects of this subsection are defined for smooth coefficients, and the constants in the estimates depend only on the bounds of the coefficients. Where we use the estimates for a measurable $\beta$, we apply them to smooth $\beta_n\to\beta$ and pass to the limit with Lemma~\ref{lem:L2}(d). Let $\PP_{s,y}$ be the law of the solution of $dZ=\sqrt{b\beta(\tau,Z)}\,dw$ with $Z_s=y$, and let $\Gamma(s,y;\tau,x)$ be its transition density. The solution of~\eqref{eq:back} is
\[
v(s,y)=\EE_{s,y}\Bigl[v_0(Z_0)+\int_s^0\psi(\tau,Z_\tau)\,d\tau\Bigr].
\]
We quote two theorems. The Harnack inequality of Krylov and Safonov~\cite{KrylovSafonov1980}, in the form of~\cite[Theorem~2.2]{SafonovYuan1999}, compares a nonnegative solution $v$ of~\eqref{eq:back} with $\psi=0$ at two points: $v(\tau,x)\le C\,v(s,y)$ if $s<\tau$ and if the distance of the two points to the boundary of the domain, the distance between them and $\sqrt{\tau-s}$ are comparable. The doubling theorem of Safonov and Yuan~\cite[Theorem~1.1]{SafonovYuan1999} states that
\begin{equation}\label{eq:SY}
\PP_{s,y}\bigl(|Z_\tau-x|<2\varrho\bigr)\le C_K\,\PP_{s,y}\bigl(|Z_\tau-x|<\varrho\bigr)\qquad\text{if }|x-y|\le K\sqrt{\tau-s},\ \varrho>0 .
\end{equation}
Both hold for smooth coefficients with constants that depend only on the bounds. Since $Z$ is a Brownian motion with a changed time,
\begin{equation}\label{eq:Ztail}
\begin{aligned}
\PP_{s,y}\Bigl(\sup_{\tau\le s+t}|Z_\tau-y|\ge\varrho\Bigr)&\le C\,e^{-c\varrho^2/t},\\
\PP_{s,y}\bigl(|Z_{s+t}-x|<\varrho\bigr)&\ge c_K\qquad\text{if }|x-y|\le K\varrho\text{ and }\tfrac1K\varrho^2\le t\le K\varrho^2 .
\end{aligned}
\end{equation}

For $\psi\ge0$, let $v_\psi$ be the solution with $v_0=0$. Let $B_\varrho(x)=]x-\varrho,x+\varrho[$ and $B_\varrho=B_\varrho(0)$.

\begin{lemma}[Profile]\label{lem:profile}
Let $\psi\ge0$ have its support in $]-\varrho^2/4,0[\,\times B_{\varrho/2}$. For $s\le-\varrho^2$,
\begin{equation}\label{eq:profile}
v_\psi(s,y)\le C\,e^{-cy^2/|s|}\,\inf_{|x|\le\sqrt{|s|}}v_\psi(s,x).
\end{equation}
The same holds for $y\mapsto\Gamma(s,y;\tau,x)$, and for $y\mapsto\PP_{s,y}(|Z_\tau-x|<\varrho)$ if $\tau-s\ge4\varrho^2$, with $|s|$ and $y$ replaced by $\tau-s$ and $y-x$.
\end{lemma}
\begin{proof}
By scaling, let $s=-1$ and $\varrho\le1$, let $u(\tau,y)=v_\psi(-\tau,y)$ and $i=\inf_{|x|\le1}u(1,x)$. In the region $|y|>\frac12$ there is no source, and $u$ and all its derivatives vanish at $\tau=0$. Hence $u$, extended by $0$ for $\tau<0$, is a nonnegative solution in this region on both sides of $\tau=0$. The Harnack inequality gives $u(\tau,\pm1)\le C\,u(\frac{15}{16},\pm1)$ for $0\le\tau\le\frac78$. For $\tau>\frac14$ there is no source at all, and $u(\frac{15}{16},\pm1)\le Ci$ and $\sup_{|x|\le1}u(\frac78,x)\le Ci$. By the maximum principle in $\{|y|>1\}$, $\sup_yu(\frac78,y)\le Ci$. After the time $\frac78$ the supremum does not increase. This is~\eqref{eq:profile} for $|y|\le2$. If $|y|>2$, then the path started at $(-1,y)$ contributes to $u(1,y)$ only if it reaches $\pm1$ before the time $0$. Hence $u(1,y)\le Ci\,\PP_{-1,y}(\text{$Z$ reaches }\pm1)\le Ci\,e^{-cy^2}$. The other statements are limit cases, where $\psi$ approaches a Dirac measure at $(\tau,x)$ or the uniform measure on $\{\tau\}\times B_\varrho(x)$.
\end{proof}

Let $S\ge1$, and let $\pi$ be the solution of the forward equation $\partial_s\pi=\frac12\partial_{yy}(b\beta\pi)$ with $\pi(-2S,\cdot)=1$. For an interval $\mathsf I$ we write $\pi(s,\mathsf I)=\int_{\mathsf I}\pi(s,y)\,dy=\int\PP_{-2S,y}(Z_s\in\mathsf I)\,dy$. By duality, for every solution $v=v_\psi$ and every $s\in[-2S,0]$ before the support of $\psi$,
\begin{equation}\label{eq:dual}
\int\pi(s,y)\,v_\psi(s,y)\,dy=\int v_\psi(-2S,y)\,dy .
\end{equation}

\begin{lemma}[Doubling]\label{lem:doubling}
For $s\in[-2S,0[$ and $\varrho\ge\frac14\sqrt S$, $c\varrho\le\pi(s,B_\varrho(x))\le C\varrho$. For $s\in[-S,0[$ and all $\varrho>0$, $\pi(s,B_{2\varrho}(x))\le C\,\pi(s,B_\varrho(x))$. Consequently, $\pi(s,B_\varrho(x'))\le C\bigl(1+\frac{|x-x'|+\varrho}{\varrho'}\bigr)^q\pi(s,B_{\varrho'}(x))$ in the second case, and in the first case if $\varrho'\ge\frac14\sqrt S$.
\end{lemma}
\begin{proof}
Let $\varrho\ge\frac14\sqrt S$, so that $s+2S\le32\varrho^2$. The first line of~\eqref{eq:Ztail} gives the upper bound. For the lower bound, if $s+2S\le c\varrho^2$ with a small $c$, then the same line shows that $\PP_{-2S,y}(|Z_s-x|<\varrho)\ge\frac12$ for $|y-x|\le\frac\varrho2$. If $s+2S\ge c\varrho^2$, we use the second line. Let $s\ge-S$ and $\varrho<\frac14\sqrt S$. The function $\Phi(y)=\PP_{-2S,y}(|Z_s-x|<2\varrho)$ satisfies the last statement of Lemma~\ref{lem:profile}, because $s+2S\ge S\ge4(2\varrho)^2$. Hence
\[
\pi(s,B_{2\varrho}(x))=\int\Phi\,dy\le C\sqrt S\inf_{|y-x|\le\sqrt S}\Phi(y)\le C\int_{|y-x|\le\sqrt S}\Phi(y)\,dy .
\]
For $|y-x|\le\sqrt S\le\sqrt{s+2S}$, \eqref{eq:SY} bounds $\Phi(y)$ by $C\,\PP_{-2S,y}(|Z_s-x|<\varrho)$.
\end{proof}

The next lemma is a quantitative form of loss of memory. Let $\varrho_0>0$, $\varrho_k=2^k\varrho_0$ and $s_k=-\varrho_k^2$. For $k<l$, let $\mathsf T_{l,k}$ be the operator that maps the values at $s_k$ of a solution of~\eqref{eq:back} without source to its values at $s_l$.

\begin{lemma}[Contraction]\label{lem:contraction}
There are $C$ and $\theta<1$ such that, if $k<l$, $s_l\ge-2S$, $|w(y)|\le e^{-|y|/\varrho_k}$ and $\int w(y)\,\pi(s_k,y)\,dy=0$, then
\begin{equation}\label{eq:contraction}
|\mathsf T_{l,k}w(y)|\le C\,\theta^{\,l-k}\,\frac{\pi(s_k,B_{\varrho_k})}{\pi(s_l,B_{\varrho_l})}\;e^{-|y|/\varrho_l}.
\end{equation}
\end{lemma}
\begin{proof}
For $j<l$, $s_{j+1}=4s_j\ge-2S$ gives $s_j\ge-S/2$, so Lemma~\ref{lem:doubling} applies to all the balls below. Let $w_j=\mathsf T_{j,k}w$ and $\mathsf W_j=\pi(s_j,\cdot)\,w_j$. Then $\mathsf W_{j+1}(y)=\int\mathsf W_j(x)\,\mathsf K_j(x,y)\,dx$ with
\[
\mathsf K_j(x,y)=\frac{\pi(s_{j+1},y)\,\Gamma_x(y)}{\pi(s_j,x)},\qquad\Gamma_x(y)=\Gamma(s_{j+1},y;s_j,x),\qquad\int\mathsf K_j(x,y)\,dy=1 .
\]
Thus $\mathsf W_j$ is the evolution of a signed measure with total mass zero under a Markov chain. We check the conditions of Harris' theorem.

\textit{Upper bound.} Let $i_x$ be the infimum of $\Gamma_x$ over $|y-x|\le\sqrt3\,\varrho_j$. By Lemma~\ref{lem:profile}, $\Gamma_x(y)\le Ce^{-c|x-y|^2/\varrho_{j+1}^2}i_x$, and $\pi(s_j,x)=\int\pi(s_{j+1},y)\Gamma_x(y)\,dy\ge i_x\,\pi(s_{j+1},B_{\sqrt3\varrho_j}(x))$. With doubling,
\begin{equation}\label{eq:Kup}
\frac{\Gamma_x(y)}{\pi(s_j,x)}\le\frac{C\,e^{-c|x-y|^2/\varrho_{j+1}^2}}{\pi(s_{j+1},B_{\varrho_{j+1}}(x))}.
\end{equation}

\textit{Lower bound.} Let $|x|\le K\varrho_j$ and $|y|\le\varrho_{j+1}$. By the maximum principle, Lemma~\ref{lem:profile} at the time $s'=s_j-\frac32\varrho_j^2$ and the Harnack inequality between $s'$ and $s_{j+1}$, $\sup_z\Gamma_x(z)\le C_K\Gamma_x(y)$. With the Gaussian profile and doubling, $\pi(s_j,x)\le C_K\Gamma_x(y)\,\pi(s_{j+1},B_{\varrho_{j+1}})$. Hence $\mathsf K_j(x,\cdot)\ge c_K\,\mathsf p_{j+1}$, where $\mathsf p_{j+1}$ is the probability measure proportional to $\pi(s_{j+1},\cdot)$ on $B_{\varrho_{j+1}}$.

\textit{Drift.} Let $U_j(x)=e^{3|x|/(4\varrho_j)}$. By~\eqref{eq:Kup} and doubling on the shells $n\varrho_{j+1}\le|y-x|<(n+1)\varrho_{j+1}$,
\[
\int U_{j+1}(y)\,\mathsf K_j(x,y)\,dy\le e^{3|x|/(8\varrho_j)}\sum_{n\ge0}C\,e^{n+1-cn^2}(n+2)^q\le C\,U_j(x)^{1/2}\le\tfrac14U_j(x)+C_1 .
\]

\textit{Contraction.} This is the argument of Hairer and Mattingly~\cite{HairerMattingly2011}. For $b_0>0$ let $\|\mathsf W\|_j=\int(1+b_0U_j)\,d|\mathsf W|$. Every measure with mass zero can be written as an integral of differences $\delta_x-\delta_{x'}$ with respect to a positive measure, without cancellation, and $\|\delta_x-\delta_{x'}\|_j=2+b_0\Sigma$ with $\Sigma=U_j(x)+U_j(x')$. Let $n=\|\mathsf K_j(x,\cdot)-\mathsf K_j(x',\cdot)\|_{j+1}$. If $\Sigma\ge8C_1$, the drift bound gives $n\le2+\frac{b_0}4\Sigma+2b_0C_1\le2+\frac{b_0}2\Sigma\le\frac{2+4b_0C_1}{2+8b_0C_1}(2+b_0\Sigma)$. If $\Sigma\le8C_1$, then $|x|,|x'|\le K\varrho_j$ for a constant $K$, and the two kernels have the common part $c_K\mathsf p_{j+1}$. With $b_0=c_K/(2C_1)$, $n\le2(1-c_K)+\frac{b_0}4\Sigma+2b_0C_1\le\max(1-\frac{c_K}2,\frac14)(2+b_0\Sigma)$. Hence there is $\theta<1$ with $\|\mathsf W_{j+1}\|_{j+1}\le\theta\|\mathsf W_j\|_j$.

\textit{Conclusion.} By doubling, $\|\mathsf W_k\|_k\le C\,\pi(s_k,B_{\varrho_k})$, so that $\|\mathsf W_{l-1}\|_{l-1}\le C\theta^{l-k}\pi(s_k,B_{\varrho_k})$. By~\eqref{eq:Kup},
\[
|\mathsf T_{l,k}w(y)|\le\int\frac{\Gamma_x(y)}{\pi(s_{l-1},x)}\,|\mathsf W_{l-1}(x)|\,dx\le\int\frac{C\,e^{-c|x-y|^2/\varrho_l^2}}{\pi(s_l,B_{\varrho_l}(x))}\,|\mathsf W_{l-1}(x)|\,dx .
\]
Finally, $e^{-c|x-y|^2/\varrho_l^2}\le C\,e^{-|y|/\varrho_l}e^{|x|/\varrho_l}$, doubling replaces $B_{\varrho_l}(x)$ by $B_{\varrho_l}$ with a factor $(1+|x|/\varrho_l)^q$, and $(1+|x|/\varrho_l)^qe^{|x|/\varrho_l}\le C\,U_{l-1}(x)$ because $\varrho_l=2\varrho_{l-1}$ and $\frac12<\frac34$.
\end{proof}

\section{Families of solutions}\label{sec:family}

\subsection{The statement}

Let $I=[\frac14\am,\frac12\am]$. For $S\ge1$, let $Q_S=]-2S,0[\,\times\,]-2S,2S[$.

\begin{definition}\label{def:family}
A \emph{normalized family} on $Q_S$ with the error $\epsilon\in\oointerval01$ is a measurable family of positive measures $\mathsf m_{s,\xi}$ on $[\am,\ap]$, $(s,\xi)\in Q_S$, with $|\mathsf m_{s,\xi}([\am,\ap])-1|\le\epsilon$, such that the functions $F_z=\int\frac a{a-z}\,\mathsf m_{s,\xi}(da)$ satisfy, for every $b\in I$,
\begin{equation}\label{eq:family}
\partial_sF_b=\frac12\,\partial_{\xi\xi}(b\beta F_b)+\partial_{\xi\xi}\mathsf e_b+\partial_\xi\mathsf e'_b+\delta_{s_*}(ds)\,j_b
\end{equation}
in the sense of distributions in $Q_S$. Here $\beta$ is measurable, lies between two positive constants and does not depend on $b$, $s_*\in[-2S,0[$, and $\|\mathsf e_b\|_{L^2(Q_S)}$, $\|\mathsf e_b'\|_{L^2(Q_S)}$ and $\|j_b\|_{L^2}$ are at most $\epsilon$.
\end{definition}

Here are the first two changes with respect to~\cite{Rubtsov2026b}. The errors have to be small only in mean square, and the family may have one small jump in time. Fix a smooth function $\psi_*\ge0$ with integral $1$ and support in $]-1,0[\,\times\,]-1,1[$, which is bounded below by a positive constant on $]-\frac34,-\frac14[\,\times\,]-\frac12,\frac12[$. Let $\mathfrak B$ be the set of the functions $k^{-3}\psi_*(k^{-2}(s-s'),k^{-1}(\xi-\xi'))$ with $\frac14\le k\le1$ whose support is in $]-1,0[\,\times\,]-1,1[$.

\begin{proposition}[Families]\label{prop:family}
There are $C$, $q$, $\gamma>0$ and $S_0$, which depend only on $\am$, $\ap$ and the bounds of $\beta$, such that for every normalized family on $Q_S$ with $S\ge S_0$ and $S^{q+1}\epsilon\le1$,
\[
\Bigl|\iint F_z\,\psi_1\,d\xi\,ds-\iint F_z\,\psi_2\,d\xi\,ds\Bigr|\le C\,S^{-\gamma}\qquad\text{for }\psi_1,\psi_2\in\mathfrak B,\ \operatorname{dist}(z,[\am,\ap])\ge\tfrac14\am .
\]
\end{proposition}

We extend $\beta$ by $1$ outside $Q_S$. Let $\underline\beta>0$ be such that $\beta$ and $b\beta$ lie in $[\underline\beta,\underline\beta^{-1}]$ for $b\in[\frac18\am,4\ap]$. For $\psi\in\mathfrak B$ and $\operatorname{Re}\zeta>0$, let $v^\zeta_\psi$ be the solution of~\eqref{eq:back} with $v_0=0$, and let
\[
M_\psi(\zeta)\defeq\int v^\zeta_\psi(-2S,y)\,dy .
\]
By Lemma~\ref{lem:L2} with $\phi(y)=e^{\sqrt{1+y^2}}$, this integral converges and is an analytic function of $\zeta$.

\subsection{Testing the equation}

\begin{lemma}\label{lem:testing}
There are $q$ and $c$ such that, for $S\ge S_0$, $\psi\in\mathfrak B$, $b\in I$ and $s_1\in\{-2S,-S\}$,
\[
\Bigl|\iint F_b\,\psi\,d\xi\,ds-\int F_b(s_1,\xi)\,v^b_\psi(s_1,\xi)\,\chi(\xi)\,d\xi\Bigr|\le S^q(\epsilon+e^{-cS}),
\]
where $\chi$ is a smooth cut-off function with $\chi=1$ on $[-S,S]$, $\chi=0$ outside $[-\frac32S,\frac32S]$ and $|\chi'|+|\chi''|\le C$.
\end{lemma}
\begin{proof}
By~\eqref{eq:family}, $s\mapsto\int F_b(s,\cdot)\Phi\,d\xi$ has a version that is continuous except at $s_*$, for smooth $\Phi$ with compact support, so that the values at $s_1$ are defined as limits from the right. Let $v=v^b_\psi$. We test~\eqref{eq:family} with $v\chi$, which has its second derivatives in $L^2$. Since $\partial_sv=-\frac12b\beta\,\partial_{\xi\xi}v-\psi$,
\[
\frac d{ds}\int F_bv\chi=-\int F_b\psi+\int\tfrac12b\beta F_b(2\partial_\xi v\,\chi'+v\chi'')+\int\mathsf e_b\,\partial_{\xi\xi}(v\chi)-\int\mathsf e_b'\,\partial_\xi(v\chi)+\delta_{s_*}\int j_bv\chi .
\]
By Lemma~\ref{lem:L2}, $\|\partial_{\xi\xi}v\|_{L^2}+\sup_s\|\partial_\xi v(s)\|_{L^2}\le C$, and $0\le v\le C$. By the Cauchy--Schwarz inequality, the terms with $\mathsf e_b$, $\mathsf e'_b$ and $j_b$ contribute at most $S^q\epsilon$. For $|\xi|\ge S-1$, \eqref{eq:Ztail} gives $v\le Ce^{-c\xi^2/S}$, and an integration by parts with a cut-off function gives $\iint_{|\xi|\ge S}|\partial_\xi v|^2\le S^qe^{-cS}$. Since $F_b$ is bounded, the terms with $\chi'$ and $\chi''$ are at most $S^qe^{-cS}$.
\end{proof}

\subsection{An analytic function without zeros}

\begin{lemma}\label{lem:zerofree}
There is $\delta_0>0$ such that, for $S\ge S_0$, $\psi\in\mathfrak B$ and
\[
\zeta\in\mathcal O\defeq\bigl\{\zeta\in\mathbb C:\ \tfrac18\am<\operatorname{Re}\zeta<4\ap,\ |\operatorname{Im}\zeta|<\delta_0\am\bigr\},
\]
$M_\psi(\zeta)\ne0$, and $M_\psi$ has an analytic logarithm in $\mathcal O$ that is real for real $\zeta$ and bounded by $C\log S$.
\end{lemma}
\begin{proof}
For real $\zeta=b$, $v^b_\psi>0$ and $M_\psi(b)>0$. For complex $\zeta$ near $b$, the solution $v^\zeta_\psi$ need not be close to $v^b_\psi$ after a long time. It stays close to the product of $v^b_\psi$ and a complex number that depends on the time. We follow this number over groups of consecutive scales. In each group, the part of the perturbation that is parallel to $v_\psi^b$ changes the number, and Lemma~\ref{lem:contraction} contracts the rest.

It is enough to prove the lemma for smooth $\beta$ with constants that depend only on the bounds of $\beta$. Indeed, let smooth $\beta_n$ tend to $\beta$ almost everywhere with the same bounds. By Lemma~\ref{lem:L2}(d) with the weight $e^{\sqrt{1+y^2}}$, the functions $M_\psi$ for $\beta_n$ converge at every point of $\mathcal O$ to $M_\psi$ for $\beta$. Their logarithms are analytic and bounded by $C\log S$, uniformly in $n$. Hence $|M_\psi|\ge S^{-C}$ in the limit. By Montel's theorem, a subsequence of the logarithms converges locally uniformly, and its limit is an analytic logarithm of $M_\psi$ with the same bound that is real for real $\zeta$.

Let $\beta$ be smooth, and let $\zeta\in\mathcal O$ and $b=\operatorname{Re}\zeta\in[\frac18\am,4\ap]$. Write $2S=4^{\mathsf N}\varrho_0^2$ with an integer $\mathsf N$ and $2\le\varrho_0<4$. Let $\varrho_k=2^k\varrho_0$ and $s_k=-\varrho_k^2$ for $0\le k\le\mathsf N$, so that $s_{\mathsf N}=-2S$. Let $\mathsf T_{l,k}$ and $\pi$ be the objects of Section~\ref{sec:linear} for the coefficient $b\beta$, $v^b=v^b_\psi$, $v^\zeta=v_\psi^\zeta$,
\begin{gather*}
\mathsf i_k=\inf_{|x|\le\varrho_k}v^b(s_k,x),\qquad\hat v_k=\frac{v^b(s_k)}{\mathsf i_k},\qquad\mathsf t_{kl}=\frac{\mathsf i_l}{\mathsf i_k}\quad(k<l),\\
N_k(w)^2=\varrho_k\int e^{3|y|/\varrho_k}|w'(y)|^2dy .
\end{gather*}
By the Cauchy--Schwarz inequality, $|w(y)|\le N_k(w)\,e^{-|y|/\varrho_k}$.

\textit{(i) The reference function.} By Lemma~\ref{lem:profile}, $\hat v_k\ge1$ on $B_{\varrho_k}$ and $\hat v_k\le Ce^{-cy^2/\varrho_k^2}$. The identity $\mathsf T_{l,k}\hat v_k=\mathsf t_{kl}\hat v_l$, \eqref{eq:dual} and doubling show that $\mathsf t_{kl}$ is comparable to $\pi(s_k,B_{\varrho_k})/\pi(s_l,B_{\varrho_l})$. Moreover $\mathsf i_{k+1}\ge c\,\mathsf i_k$ by~\eqref{eq:Ztail}, $\mathsf i_l\le C\mathsf i_k$ because the supremum of $v^b$ does not increase with $|s|$ after the source, and $c\le\mathsf i_0\le C$ because $\psi$ is bounded above, and below on a cylinder. By~\eqref{eq:gradv} on $]s_k,s_{k-1}[$ with the weight $\exp(3\sqrt{1+y^2/\varrho_k^2})$, and by~\eqref{eq:L2} for $k=0$, $N_k(\hat v_k)\le C$.

\textit{(ii) Contraction for $N$.} Let $w$ be real with $\int w\,\pi(s_k,\cdot)=0$ and $N_k(w)\le1$, and let $l\ge k+2$. By Lemma~\ref{lem:contraction} up to $l-1$ and (i), $|\mathsf T_{l-1,k}w|\le C\theta^{l-k}\mathsf t_{kl}\,e^{-2|y|/\varrho_l}$. The same bound with another constant holds for the solution on $]s_l,s_{l-1}[$, and $N_l(\mathsf T_{l,k}w)\le C\theta^{l-k}\mathsf t_{kl}$ follows from~\eqref{eq:gradv}.

\textit{(iii) Induction.} We show that, for suitable indices $k$, there is $\vartheta_k\in\mathbb C\setminus\{0\}$ with
\begin{equation}\label{eq:induct}
v^\zeta(s_k)=\vartheta_k(\hat v_k+\varpi_k),\qquad N_k(\varpi_k)\le e_0 .
\end{equation}
The constants are chosen in the order $e_0$, $n_0$, $\delta_0$. For $k=0$, $v^\zeta-v^b$ solves the equation with the coefficient $b\beta$, zero terminal value and the source $\frac i2\operatorname{Im}\zeta\,\beta\,\partial_{yy}v^\zeta$. By~\eqref{eq:L2}, $N_0(v^\zeta(s_0)-v^b(s_0))\le C\delta_0$, and~\eqref{eq:induct} holds with $\vartheta_0=\mathsf i_0$ if $\delta_0$ is small. Suppose that it holds for $k$, and let $n_0\le l-k\le2n_0$. On $]s_l,s_k[$ write $v^\zeta=\mathsf T\,v^\zeta(s_k)+y^\zeta$, where $y^\zeta$ has zero terminal value at $s_k$ and the source $\frac i2\operatorname{Im}\zeta\,\beta\,\partial_{yy}v^\zeta$. By~\eqref{eq:L2} in the units of $\varrho_k$, applied to $v^\zeta$ and then to $y^\zeta$, $N_l(y^\zeta(s_l))\le C(n_0)\,\delta_0\,|\vartheta_k|$. Let
\[
\epsilon_k=\frac{\int \varpi_k\,\pi(s_k,\cdot)}{\int\hat v_k\,\pi(s_k,\cdot)},\qquad w=\varpi_k-\epsilon_k\hat v_k .
\]
Since $|\varpi_k|\le e_0e^{-|y|/\varrho_k}$, doubling gives $|\epsilon_k|\le Ce_0\le\frac12$ if $e_0$ is small, and $N_k(w)\le Ce_0$. By (ii), applied to the real and imaginary parts of $w$, \eqref{eq:induct} holds for $l$ with $\vartheta_l=\vartheta_k(1+\epsilon_k)\mathsf t_{kl}$ and
\[
\varpi_l=\frac{\mathsf T_{l,k}w+y^\zeta(s_l)/\vartheta_k}{(1+\epsilon_k)\,\mathsf t_{kl}},\qquad N_l(\varpi_l)\le C\theta^{n_0}e_0+C'(n_0)\,\delta_0\le e_0,
\]
if first $n_0$ is large and then $\delta_0$ is small.

\textit{(iv) End.} If $\mathsf N\ge n_0$, we reach $k=\mathsf N$ with blocks of lengths between $n_0$ and $2n_0$. Then $M_\psi(\zeta)=\vartheta_{\mathsf N}(\int\hat v_{\mathsf N}+\int \varpi_{\mathsf N})$ with $2\varrho_{\mathsf N}\le\int\hat v_{\mathsf N}\le C\varrho_{\mathsf N}$ and $|\int \varpi_{\mathsf N}|\le2e_0\varrho_{\mathsf N}\le\frac12\varrho_{\mathsf N}$. Hence $M_\psi(\zeta)\ne0$. We define the logarithm of $M_\psi(\zeta)$ as $\log\mathsf i_0+\sum\log((1+\epsilon_k)\mathsf t_{kl})+\log(\int\hat v_{\mathsf N}+\int \varpi_{\mathsf N})$ with the principal logarithms. Each term is bounded by a constant, except for the last one, which is bounded by $C\log S$, and the number of terms is at most $C\log S$. On the simply connected set $\mathcal O$, $M_\psi$ has an analytic logarithm that is real for real $\zeta$. To see that it is the one that we have defined, it is enough that the latter is continuous on the segment from $\operatorname{Re}\zeta$ to $\zeta$, which lies in $\mathcal O$ and on which $b$ is fixed. This is true, because $v^{\zeta}(s_k)$, and therefore $\varpi_k$ and $\epsilon_k$, depend continuously on $\zeta$ by Lemma~\ref{lem:L2}(d).
\end{proof}

\subsection{Proof of Proposition~\ref{prop:family}}

Let $\psi_1,\psi_2\in\mathfrak B$, $M_i=M_{\psi_i}$ and $\mathsf F_i(z)=\iint F_z\psi_i\,d\xi\,ds=\int\frac a{a-z}\,\mu_i(da)$, where $\mu_i=\iint\mathsf m_{s,\xi}\,\psi_i\,d\xi\,ds$ is a positive measure on $[\am,\ap]$ with a mass in $[1-\epsilon,1+\epsilon]$. Let $q$ be larger than the exponent of Lemma~\ref{lem:testing}, so that the right side in that lemma is at most $CS^{-1}$.

\textit{Step 1: the ratios are close on $I$.} Let $b\in I$. Since $1\le\frac a{a-b}\le2$ on $[\am,\ap]$, $\frac12\le F_b\le4$. Let $v_i=v^b_{\psi_i}$. By Lemma~\ref{lem:testing} with $s_1=-2S$, $\mathsf F_i(b)$ is comparable to $\int v_i(-2S)\chi=M_i(b)+O(S^{-1})$, and $C^{-1}\le M_i(b)\le C$. We now take $s_1=-S$ and write $S=4^l\varrho_0^2$ with an integer $l$ and $2\le\varrho_0<4$. For the next estimate we may assume that $\beta$ is smooth, because both sides of the result pass to the limit by Lemma~\ref{lem:L2}(d). The function $w=\frac{v_1}{M_1(b)}-\frac{v_2}{M_2(b)}$ satisfies $\int w(s_0,\cdot)\,\pi(s_0,\cdot)=0$ by~\eqref{eq:dual}. It is bounded by $Ce^{-|y|/\varrho_0}$, and $\pi(s_0,B_{\varrho_0})\le CM_i(b)/\inf_{B_{\varrho_0}}v_i(s_0)\le C$. By Lemmas~\ref{lem:contraction} and~\ref{lem:doubling}, $\int|w(-S,y)|\,dy\le C\theta^l\le CS^{-\gamma_0}$ with $\gamma_0\in\ocinterval01$. Hence $\mathsf F_1(b)/M_1(b)$ and $\mathsf F_2(b)/M_2(b)$ differ by at most $CS^{-\gamma_0}$, and
\begin{equation}\label{eq:onI}
\Bigl|\log\frac{\mathsf F_1(b)}{\mathsf F_2(b)}-\log\frac{M_1(b)}{M_2(b)}\Bigr|\le C\,S^{-\gamma_0}\qquad(b\in I).
\end{equation}

\textit{Step 2: two analytic functions.} This is the third change with respect to~\cite{Rubtsov2026b}, where roots of high order take the place of the logarithm. If $z\notin[\am,\ap]$, then the numbers $\frac a{a-z}$, $a\in[\am,\ap]$, belong to an open half-plane whose boundary contains $0$, because the segment $[\am,\ap]-z$ does not contain $0$. Hence $\mathsf F_i(z)\ne0$, and $z\mathsf F_i(z)$ tends to $-\int a\,\mu_i(da)\ne0$ as $|z|\to+\infty$. The function
\[
f(z)=\log\frac{\mathsf F_1(z)}{\mathsf F_2(z)},
\]
with the values $f(b)\in\R$ for $b\in I$, is analytic outside $[\am,\ap]$, also at infinity. Since the arguments of $\mathsf F_1(z)$ and $\mathsf F_2(z)$ lie in a common interval of length $\pi$, $|\operatorname{Im}f|\le\pi$. If $\operatorname{dist}(z,[\am,\ap])\ge d$, then $|f(z)|\le C(d)$, since $c(d)\le(1+|z|)|\mathsf F_i(z)|\le C(d)$. By Lemma~\ref{lem:zerofree}, $\tilde f=\log(M_1/M_2)$ is analytic in $\mathcal O$ and bounded by $C\log S$.

\textit{Step 3: comparison on a curve.} Let $d\le\frac1{12}\am$ be such that the points at a distance of at most $3d$ from $[\am,\ap]$ belong to $\mathcal O$. The set $U=\{z\in\mathcal O:\operatorname{dist}(z,[\am,\ap])>d\}$ is connected and contains $I$, and $|f-\tilde f|\le C\log S$ in $U$. Let $\mathsf h$ be the harmonic function in $U\setminus I$ with the boundary values $1$ on $I$ and $0$ on $\partial U$. By~\eqref{eq:onI} and the maximum principle for the subharmonic function $\log|f-\tilde f|$,
\[
|f-\tilde f|\le C\log S\;S^{-\gamma_0\mathsf h}\qquad\text{in }U\setminus I .
\]
On the closed curve $\mathcal K=\{\operatorname{dist}(z,[\am,\ap])=2d\}$, $\mathsf h$ is bounded below by a positive constant. Hence $|f-\tilde f|\le CS^{-2\gamma}$ on $\mathcal K$ with some $\gamma>0$.

\textit{Step 4: conclusion.} Let $\operatorname{dist}(z,[\am,\ap])\ge3d$. Cauchy's formula for $f$ outside $\mathcal K$ and Cauchy's theorem for $\tilde f(w)/(w-z)$ inside $\mathcal K$ give
\[
f(\infty)-f(z)=\frac1{2\pi i}\oint_{\mathcal K}\frac{f(w)}{w-z}\,dw=\frac1{2\pi i}\oint_{\mathcal K}\frac{f(w)-\tilde f(w)}{w-z}\,dw=O(S^{-2\gamma}).
\]
The point $z=0$ is admissible, and $f(0)=\log\frac{\mu_1([\am,\ap])}{\mu_2([\am,\ap])}=O(\epsilon)$. Hence $|f(z)|\le CS^{-\gamma}$, and $|\mathsf F_1(z)-\mathsf F_2(z)|=|\mathsf F_2(z)||e^{f(z)}-1|\le CS^{-\gamma}$.\qed

\section{Regularity of the conditional law}\label{sec:regularity}

\subsection{The equation of the frozen transforms}

Fix a calibrated model and a time $s_0$. For $z\notin[\am,\ap]$ let $\varphi_z(a)=\frac a{a-z}$ and, for $t\ge s_0$,
\[
m_z(t,x)=p(t,x)\,\EE[\varphi_z(A_{s_0})\mid X_t=x],\qquad g_z(t,x)=p(t,x)\,\EE\Bigl[\frac{A_t-A_{s_0}}{A_{s_0}-z}\Bigm|X_t=x\Bigr].
\]

\begin{lemma}\label{lem:frozen}
In the sense of distributions on $\oointerval{s_0}T\times\R$,
\begin{equation}\label{eq:frozen}
\partial_tm_z=\frac12(\partial_{xx}+\partial_x)\bigl(zLm_z+\sigma^2p+zLg_z\bigr),
\end{equation}
and $t\mapsto\int f(x)\,m_z(t,x)\,dx$ is continuous on $[s_0,T]$ for every $f\in C_c(\R)$.
\end{lemma}
\begin{proof}
It\^o's formula for $f(X_t)$, multiplied by $\varphi_z(A_{s_0})$, gives the equation $\partial_tm_z=\frac12(\partial_{xx}+\partial_x)(Lf_z)$ with $f_z=p\,\EE[A_t\varphi_z(A_{s_0})\mid X_t=x]$. Since $a\varphi_z(a)=a+z\varphi_z(a)$,
\[
A_t\,\varphi_z(A_{s_0})=z\varphi_z(A_{s_0})+A_t+(A_t-A_{s_0})\bigl(\varphi_z(A_{s_0})-1\bigr),\qquad\varphi_z(a)-1=\frac z{a-z},
\]
and $L\,\EE[A_t\mid X_t=x]=\sigma^2$. The continuity follows from that of the paths.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:regularity}}

Let $\bar t\in[t_*,T]$, $\bar x\in\R$, $\varrho\in\ocinterval0{\ell(\bar x)}$, $\delta=\varrho/\ell(\bar x)$ and $S=\delta^{-\gamma_1}$ with a small $\gamma_1>0$. We show first that two averages of $G_z$ over cylinders of size $\varrho$ at $(\bar t,\bar x)$ differ by at most $C\delta^\alpha$. We may assume that $\delta$ is small. Let $s_0=\bar t-2S\varrho^2$. Then $s_0\ge t_*/2$ and $S\delta\le\frac14$. We write $t=\bar t+\varrho^2s$ and $x=\bar x+\varrho\xi$ with $(s,\xi)\in Q_S$, and $\bar p=p(\bar t,\bar x)$.

\textit{Step 1: a normalized family.} Let
\[
\mathsf m_{s,\xi}(da)=\frac{p(t,x)}{\bar p}\,\PP(A_{s_0}\in da\mid X_t=x),\qquad F_z=\frac{m_z(t,x)}{\bar p} .
\]
The distance from $(t,x)$ to $(\bar t,\bar x)$ is at most $4S\varrho$, so that~\eqref{eq:p3} gives $|p(t,x)/\bar p-1|\le C(S\delta)^{\alpha_1}$. In the new coordinates, \eqref{eq:frozen} is~\eqref{eq:family} with $\beta=L$, without a jump, and with
\[
\mathsf e_b=\frac12\Bigl(\frac{\sigma^2p}{\bar p}-\sigma^2(\bar t,\bar x)\Bigr)+\frac{bLg_b}{2\bar p},\qquad\mathsf e'_b=\frac\varrho2\cdot\frac{bLm_b+\sigma^2p+bLg_b}{\bar p},
\]
because a constant may be subtracted under $\partial_{\xi\xi}$. Since $|Q_S|=8S^2$ and $\sigma$ is H\"older continuous, the first part of $\mathsf e_b$ contributes at most $S^C\delta^c$ to the norm in $L^2(Q_S)$, and $\|\mathsf e_b'\|\le CS\delta$. By the Cauchy--Schwarz inequality, $g_b^2\le Cp^2\,\EE[|A_t-A_{s_0}|^2\mid X_t=x]$, and
\begin{equation}\label{eq:moving}
\iint_{Q_S}\frac{g_b^2}{\bar p^2}\,d\xi\,ds\le\frac C{\bar p\,\varrho}\int_{-2S}^0\EE\bigl[|A_t-A_{s_0}|^2\ind_{\{|X_t-\bar x|\le2S\varrho\}}\bigr]\,ds\le C\,S^2\,(S\varrho^2)^{2H'} .
\end{equation}
The last step is Lemma~\ref{lem:increments} with $h=2S\varrho^2$ and $l=2S\varrho$. Its conditions hold, since $h(1+|\bar x|)^2=2S\delta^2\le1$, $\sqrt h\le l$ and $l=2S\delta\,\ell(\bar x)\le\ell(\bar x)$. Altogether, the error $\epsilon$ of the family is at most $S^{C}\delta^{c}$ with constants that do not depend on $\gamma_1$. We choose $\gamma_1$ such that $S^{q+1}\epsilon\le1$. By Proposition~\ref{prop:family}, two averages of $F_z$ over functions of $\mathfrak B$ differ by at most $CS^{-\gamma}$.

\textit{Step 2: from $A_{s_0}$ to $A_t$.} The functions $\varphi_z$ are Lipschitz continuous on $[\am,\ap]$, uniformly for $\operatorname{dist}(z,[\am,\ap])\ge\frac14\am$. Hence, for $\psi\in\mathfrak B$, \eqref{eq:moving} and the Cauchy--Schwarz inequality give
\[
\Bigl|\iint\Bigl(F_z-\frac p{\bar p}\,G_z\Bigr)\psi\Bigr|\le C\iint_{]-1,0[\times]-1,1[}\frac p{\bar p}\,\EE[|A_t-A_{s_0}|\mid X_t=x]\,d\xi\,ds\le C\,S\,(S\varrho^2)^{H'},
\]
and $p/\bar p$ may be replaced by $1$ with an error $C\delta^{\alpha_1}$. Therefore there is $\alpha>0$ such that
\begin{equation}\label{eq:averages}
\Bigl|\iint G_z(\bar t+\varrho^2s,\bar x+\varrho\xi)\,(\psi_1-\psi_2)(s,\xi)\,d\xi\,ds\Bigr|\le C\,\delta^\alpha\qquad(\psi_1,\psi_2\in\mathfrak B).
\end{equation}

\textit{Step 3: dyadic scales.} For a point $\theta=(t,x)$ let $\mathsf a(\theta,\varrho)=\iint G_z(t+\varrho^2s,x+\varrho\xi)\,\psi_*\,d\xi\,ds$. By~\eqref{eq:averages}, $|\mathsf a(\theta,\varrho)-\mathsf a(\theta,\varrho/2)|\le C(\varrho/\ell(x))^\alpha$. We sum over $\varrho2^{-j}$. By Lebesgue's theorem, the limit is equal to $G_z(\theta)$ almost everywhere, and we take it as the version of $G_z$. It satisfies $|G_z(\theta)-\mathsf a(\theta,\varrho)|\le C(\varrho/\ell(x))^\alpha$. Let $\theta=(t,x)$ and $\theta'=(t',x')$ with $t'\le t$ have the parabolic distance $d\le c\,\ell(x)$, and let $\varrho=4d$. The cylinder with the vertex $\theta'$ and the size $\varrho/2$ is contained in the one with the vertex $\theta$ and the size $\varrho$. By~\eqref{eq:averages}, $|\mathsf a(\theta,\varrho)-\mathsf a(\theta',\varrho/2)|\le C(d/\ell(x))^\alpha$, and the theorem follows for $G_z$. For $d\ge c\,\ell(x)$ it is trivial, because $G_z$ is bounded. Finally, $V$ is the mean of $-zG_z$ over the circle $\cC$ of Section~\ref{ssec:circle}.\qed

\subsection{A volatility that is updated at dates}

Assume~\eqref{eq:dates}, and let $|\rho|<1$, or $|\rho|=1$ and (R). Within a period the variable $A_k$ does not move, but the conditional law of $A_k$ given $X_{t_k}$ may be irregular at the date itself. The next proposition excludes this. It uses the regularity in the preceding period, which is stated for $L=\sigma^2/V$.

\begin{proposition}[Regularity at a date]\label{prop:date}
Let $1\le k<n$. Suppose that $L$ has a version with $|L(t,x)-L(t',x')|\le C(\frac{|x-x'|+|t-t'|^{1/2}}{\ell(x)})^{\alpha}$ for $t,t'\in[t_{k-1}\vee\frac{t_1}2,t_k[$. There is $\alpha'>0$ such that, for every function $\psi$ on $[\am,\ap]$ that is bounded by $1$ and has the Lipschitz constant $1$, the function $\bar\psi(x)=\EE[\psi(A_k)\mid X_{t_k}=x]$ has a version with $|\bar\psi(x)-\bar\psi(x')|\le C(|x-x'|/\ell(x))^{\alpha'}$. Consequently, the conditional law of $A_k$ given $X_{t_k}=x$ has a version that is continuous in $x$ for the weak convergence.
\end{proposition}
\begin{proof}
Fix $x$ and $h\le c\,\ell(x)^2$ with $c$ so small that $s=t_k-h\ge t_{k-1}\vee\frac{t_1}2$, and let $\ell=\ell(x)$. Put
\[
X=X_{t_k},\qquad\widehat X=X_s+\sqrt{c_s}\,(W_{t_k}-W_s),\qquad c_s=A_{k-1}L(s,X_s).
\]

\textit{Step 1: the distance of $X$ and $\widehat X$.} By the assumption on $L$ and the bounds of $c$, $\EE[|X-\widehat X|^2\mid\cF_s]\le Ch\,(\sqrt h/\ell(X_s))^{2\alpha}$. Hence~\eqref{eq:hat} holds with $t=t_k$ and $\alpha'=\alpha$, for $0<\varrho\le\sqrt h$.

\textit{Step 2: a smooth density.} Let $|\rho|<1$. By Lemma~\ref{lem:BM}, $B^\perp_{t_k}-B^\perp_s$ is independent of $\cF_s\vee\cG'_T$, and $A_k$ is $\cG'_T$-measurable. Given $\cF_s\vee\cG_T'$, $\widehat X$ is a Gaussian variable with the variance $(1-\rho^2)c_sh$. Hence the measure $\EE[\psi(A_k);\widehat X\in dy]$ has a density $\Gamma_\psi$ with
\begin{equation}\label{eq:Gamma}
|\Gamma_\psi'(y)|\le\frac C{\sqrt h}\,\int p(s,y')\,\frac{e^{-c|y-y'|^2/h}}{\sqrt h}\,dy'\le\frac C{\sqrt h}\,p(t_k,x)\,e^{C|y-x|/\ell} .
\end{equation}
Let $|\rho|=1$. We replace $A_k$ by $A_k^s$. By (R) and the Cauchy--Schwarz inequality given $\cF_s$, we obtain as in the proof of Lemma~\ref{lem:step} that
\begin{equation}\label{eq:replace}
\EE\bigl[|\psi(A_k)-\psi(A_k^s)|\,\kappa_\varrho(X-x)\bigr]\le C\,h^H\,\frac{\sqrt h}\varrho\,p(t_k,x).
\end{equation}
By Lemma~\ref{lem:BM}, the increment $W_{t_k}-W_s=\rho(B_{t_k}-B_s)$ is independent of $\cF_s\vee\widehat\cH$, and $A_k^s$ and $X_s$ are measurable with respect to this $\sigma$-algebra. Given $\cF_s\vee\widehat\cH$, $\widehat X$ is Gaussian with the variance $c_sh$, and the density $\Gamma_\psi$ of $\EE[\psi(A_k^s);\widehat X\in dy]$ satisfies~\eqref{eq:Gamma}.

\textit{Step 3: conclusion.} Let $\alpha_3=\min(\alpha,H)$, or $\alpha_3=\alpha$ for $|\rho|<1$, and choose $\varrho$ by $\varrho=\sqrt h\,(\sqrt h/\ell)^{\alpha_3/4}$. For $\varrho'\in[\frac\varrho2,\varrho]$ and $|x'-x|\le4\varrho$, \eqref{eq:hat}, \eqref{eq:Gamma} and~\eqref{eq:replace} give
\[
\Bigl|\EE[\psi(A_k)\kappa_{\varrho'}(X-x')]-\Gamma_\psi(x)\Bigr|\le C\,p(t_k,x)\,\Bigl(\frac{\sqrt h}\ell\Bigr)^{\alpha_3/4} .
\]
Indeed, $\frac h{\varrho^2}(\frac{\sqrt h}\ell)^{\alpha_3}=(\frac{\sqrt h}\ell)^{\alpha_3/2}$, $h^H\frac{\sqrt h}\varrho\le(\frac{\sqrt h}\ell)^{2H-\alpha_3/4}$ and $\frac\varrho{\sqrt h}=(\frac{\sqrt h}\ell)^{\alpha_3/4}$. The same holds for $\psi=1$, and $\EE[\kappa_{\varrho'}(X-x')]$ is comparable to $p(t_k,x)$. Hence the quotients $\EE[\psi(A_k)\kappa_{\varrho'}(X-x')]/\EE[\kappa_{\varrho'}(X-x')]$ with these $\varrho'$ and $x'$ differ by at most $C(\varrho/\ell)^{\alpha'}$ for some $\alpha'>0$. As $\varrho\to0$ they converge to $\bar\psi(x')$ for almost every $x'$, and the dyadic summation of the proof of Theorem~\ref{thm:regularity} proves the inequality. The last claim follows if we apply it to a countable family of functions $\psi$ whose linear combinations are dense in $C([\am,\ap])$.
\end{proof}

\begin{proposition}[Regularity in a period]\label{prop:period}
Under the assumptions of Theorem~\ref{thm:dates}, there are $\alpha>0$ and $C$ such that, in every calibrated model and for $1\le k<n$, $V$ and the functions $G_z$ with $\operatorname{dist}(z,[\am,\ap])\ge\frac14\am$ have versions that satisfy the inequality of Theorem~\ref{thm:regularity} for $t,t'\in[t_k,t_{k+1}[$, and for $t,t'\in[t_{n-1},T]$ if $k=n-1$.
\end{proposition}
\begin{proof}
On $[0,t_1[$, $V=A_0$ and $L=\sigma^2/A_0$ is H\"older continuous. We proceed by induction over $k\ge1$. By the preceding period, Proposition~\ref{prop:date} applies to the functions $\varphi_z$, multiplied by a constant, and $x\mapsto\EE[\varphi_z(A_k)\mid X_{t_k}=x]$ is H\"older continuous. We define $G_z(t,x)$ for $t<t_k$ by $G_z(t,x)=\EE[\varphi_z(A_k)\mid X_{t_k}=x]$ and repeat the proof of Theorem~\ref{thm:regularity} for $\bar t\in\oointerval{t_k}{t_{k+1}}$ with $A_{s_0}$ replaced by $A_k$. Then $g_z=0$. If $\bar t-2S\varrho^2<t_k$, we put
\[
\mathsf m_{s,\xi}(da)=\PP(A_k\in da\mid X_{t_k}=\bar x),\qquad\beta=1\qquad\text{for }\bar t+\varrho^2s<t_k .
\]
Here we use the continuous version of the conditional law. For these times $F_b$ is constant and satisfies~\eqref{eq:family} without errors. At $s_*=(t_k-\bar t)/\varrho^2$ the family has the jump
\[
j_b(\xi)=\frac{p(t_k,x)}{\bar p}\,\EE[\varphi_b(A_k)\mid X_{t_k}=x]-\EE[\varphi_b(A_k)\mid X_{t_k}=\bar x],\qquad x=\bar x+\varrho\xi .
\]
By~\eqref{eq:p3} and Proposition~\ref{prop:date}, it is at most $C(S\delta)^{c}$ on $]-2S,2S[$. Proposition~\ref{prop:family} applies as before. In the cylinder of size $\varrho$, the extension of $G_z$ differs from that of the family by at most $C\delta^{c}$, and Steps~2 and~3 of the proof of Theorem~\ref{thm:regularity} give the claim, also at $t=t_k$ by continuity. Since $A_T=A_{n-1}$, the same proof covers $\bar t=T$.
\end{proof}

\section{The density of the price given the scenario}\label{sec:density}

In this section $|\rho|<1$. By Lemma~\ref{lem:BM}, the conditional law of $X_t$ given $\cG'_T$ is also its conditional law given $\cG'_t$. We call it $\mu_t$.

\subsection{An equation for the conditional density}

\begin{lemma}[Equation of the conditional density]\label{lem:SPDE}
Assume \textup{(H1)} and \textup{(H2)}. For almost every $t$, $\mu_t(dx)=q(t,x)\,dx$ almost surely, where $q\ge0$, $\EE[q(t,x)]=p(t,x)$ and $\EE\int_0^T\!\int q^2\,dx\,dt<+\infty$. The density is a solution of
\begin{equation}\label{eq:SPDE}
dq=\frac12(\partial_{xx}+\partial_x)(A_tLq)\,dt-\rho\,\partial_x\bigl(\sqrt{A_tL}\,q\bigr)\,dB_t
\end{equation}
in the sense of distributions in $x$.
\end{lemma}
\begin{proof}
For $f\in C_c^\infty(\R)$, we take the conditional expectation given $\cG'_T$ in It\^o's formula for $f(X_t)$. The integral with respect to $B^\perp$ has the conditional expectation zero, because $B^\perp$ is a Brownian motion for $\cF_t\vee\cG_T'$. By the last claim of Lemma~\ref{lem:BM} and an approximation by step processes, $\EE[\int_0^tf'(X_u)\sqrt{c_u}\,dB_u\mid\cG'_T]=\int_0^t\EE[f'(X_u)\sqrt{c_u}\mid\cG'_u]\,dB_u$. This is~\eqref{eq:SPDE} for measures, with $L\mu_t$ in place of $Lq$. The measure $L\mu_t$ does not depend on the version of $L$. Indeed $\EE[\mu_t]=p(t,\cdot)\,dx$, so that $\mu_t$ almost surely does not charge a given null set.

Let $M^\eps=\kappa_\eps*\mu_t$, and let $F^\eps$ be its primitive minus a fixed smooth function $\mathsf J$ that increases from $0$ to $1$, with $\mathsf J'$ compactly supported. Then $|F^\eps|\le1$, and the tails of $X_t$ show that $\EE\int|F^\eps|^2dx\le C$. By~\eqref{eq:SPDE}, for every $x$,
\[
dF^\eps=\frac12(\partial_x+1)\,\kappa_\eps*(A_tL\mu_t)\,dt-\rho\,\kappa_\eps*(\sqrt{A_tL}\mu_t)\,dB_t .
\]
By the Cauchy--Schwarz inequality, $(\kappa_\eps*(\sqrt{A_tL}\mu_t))^2\le M^\eps\;\kappa_\eps*(A_tL\mu_t)$. We apply It\^o's formula to $|F^\eps(t,x)|^2$ for fixed $x$, where all the coefficients are bounded, and integrate in $x$. An integration by parts gives
\[
\frac d{dt}\EE\int|F^\eps|^2dx\le-(1-\rho^2)\,\EE\int M^\eps\,\kappa_\eps*(A_tL\mu_t)\,dx+C ,
\]
since $\int\mathsf J'\,\kappa_\eps*(A_tL\mu_t)\,dx\le C$ and $\int|F^\eps|\,\kappa_\eps*(A_tL\mu_t)\,dx\le C$. Hence $\EE\iint|M^\eps|^2\,dx\,dt\le C$ uniformly in $\eps$, and $\mu_t$ has a density in $L^2$.
\end{proof}

\paragraph{It\^o's formula for weighted energies.} Below, $\mathsf f(t,x)$ is the primitive of a difference of two solutions of equations of the form~\eqref{eq:SPDE}, or the primitive of the product of a solution and of a smooth function. Such a function is bounded and satisfies, in the sense of distributions in $x$,
\begin{equation}\label{eq:primitive}
d\mathsf f=\bigl(\tfrac12\partial_x\mathsf a+\mathsf a'\bigr)\,dt+\mathsf b\,dB_t .
\end{equation}
Let $\mathsf w(t,x)>0$ be a function that is Lipschitz continuous in $x$, with $d\mathsf w=\mathsf w\,(a\,dt+b\,dB_t)$ and bounded $a$ and $b$ for each $x$. We use the formula
\begin{equation}\label{eq:weighted}
\frac d{dt}\,\EE\int\mathsf w\,\mathsf f^2dx=\EE\int\Bigl(-\mathsf a\,\partial_x(\mathsf w\,\mathsf f)+2\mathsf w\,\mathsf f\,\mathsf a'+\mathsf w\,\mathsf b^2+2\mathsf w\,b\,\mathsf f\,\mathsf b+\mathsf w\,a\,\mathsf f^2\Bigr)dx
\end{equation}
in its integrated form. Suppose first that $\mathsf w$ and $\partial_x\mathsf w$ are bounded and that $\mathsf f$, $\partial_x\mathsf f$, $\mathsf a$, $\mathsf a'$ and $\mathsf b$ are square integrable with respect to $\PP\otimes dt\otimes dx$ on the support of $\mathsf w$. For each $x$, the function $\kappa_\eps*\mathsf f$ satisfies the scalar equation with the convolutions of the coefficients in~\eqref{eq:primitive}. We apply the scalar It\^o formula to $\mathsf w\,(\kappa_\eps*\mathsf f)^2$, integrate in $x$ and integrate the term with $\partial_x(\kappa_\eps*\mathsf a)$ by parts. As $\eps\to0$, all convolutions converge in the mean square, and~\eqref{eq:weighted} follows. The square integrability always comes from that of the densities in Lemma~\ref{lem:SPDE}.

In Proposition~\ref{prop:conddens} the weight is the product of an integrable function of $x$ and of a process $1/M_t$ that is not bounded, with $\sup_t\EE[1/M_t]<+\infty$. Then we stop when $1/M_t$ reaches the level $n$, take expectations, and let $n\to+\infty$ with Fatou's lemma on the left side and monotone convergence for the integrals on the right side. This gives~\eqref{eq:weighted} with an inequality, which is all that we need. The energy is finite from the beginning because $\mathsf f$ is bounded, or bounded by $M_t$, so that Gronwall's lemma applies.

The first application shows that a calibrated model is determined by its function $V$.

\begin{lemma}[Law of the paths]\label{lem:pathlaw}
Assume \textup{(H1)}, \textup{(H2)} and $|\rho|<1$, and let $s\in[0,T[$. Consider two calibrated models such that the joint law of the scenario and of the price path on $[0,s]$ is the same and $V_1=V_2$ almost everywhere on $]s,T]\times\R$. Then the two models have the same law on $[0,T]$.
\end{lemma}
\begin{proof}
Let $L$ be the common function on $]s,T]$, let $s'\in[s,T]$, and let $\Upsilon\in[0,1]$ be a measurable function of the paths of $X$ and $B^\perp$ on $[0,s']$. We write $\EE_i$ for the expectation in the model $i$. For $t\ge s'$ let $\mu_i^\Upsilon(t,dx)=\EE_i[\Upsilon;X_t\in dx\mid\cG'_T]$. This is a function of the random element that generates $\cG'_T$, which has the same law in both models. We realize $\mu_1^\Upsilon$ and $\mu_2^\Upsilon$ with the same element. As in Lemma~\ref{lem:SPDE}, $\mu_i^\Upsilon$ is a solution of~\eqref{eq:SPDE} on $[s',T]$, and $\mu_i^\Upsilon\le\mu_{t,i}$, where $\mu_{t,i}$ is the measure $\mu_t$ of the model $i$. Hence it has a density in $L^2$.

We claim that $\mu_1^\Upsilon=\mu_2^\Upsilon$ on $[s',T]$ if this holds at the time $s'$. Let $\mathsf u$ be the difference of the densities and $F$ its primitive. The two measures have the same total mass $\EE_i[\Upsilon\mid\cG'_T]$, so $F$ vanishes at $\pm\infty$, and it is square integrable by the tails of $X_t$. Since
\[
dF=\frac12(\partial_x+1)(A_tL\mathsf u)\,dt-\rho\sqrt{A_tL}\,\mathsf u\,dB_t,
\]
formula~\eqref{eq:weighted} with $\mathsf w=1$ gives
\[
\frac d{dt}\EE\int F^2dx=-(1-\rho^2)\,\EE\int A_tL\,\mathsf u^2dx+\EE\int A_tL\,\mathsf uF\,dx\le C\,\EE\int F^2dx,
\]
and $F=0$ by Gronwall's lemma.

Let $s=s_0\le s_1\le\dots\le s_n\le T$, let $f_i:\R\to[0,1]$ be continuous, and let $\Upsilon_n=\Upsilon_0\prod_{1\le i\le n}f_i(X_{s_i})$, where $\Upsilon_0\in[0,1]$ is a function of the paths of $X$ and $B^\perp$ on $[0,s]$. At the time $s$, the two measures for $\Upsilon_0$ are equal by assumption. (By Definition~\ref{def:calibrated}(a), it is enough to assume that the scenario up to the time $s$ and the price path on $[0,s]$ have the same joint law.) The measure for $\Upsilon_n$ at the time $s_n$ is the product of $f_n$ and of the measure for $\Upsilon_{n-1}$. By induction over $n$, the conditional law of $(X,(B^\perp_t)_{t\le s})$ given $\cG'_T$ is the same in both models. On $[s,T]$,
\[
\sqrt{1-\rho^2}\,dB_t^\perp=\frac{dX_t+\frac12c_t\,dt}{\sqrt{c_t}}-\rho\,dB_t,\qquad c_t=A_tL(t,X_t),
\]
so that $B^\perp$ is the same measurable function of the other variables in both models. This proves the lemma.
\end{proof}

\subsection{A bound that does not depend on the scenario}

We assume the hypotheses of Theorem~\ref{thm:continuous}. The density $q$ depends on the scenario and may be large at some points. The next proposition controls it by its own averages. Its constant does not depend on the radius $\delta$. This is essential, because the proof of Theorem~\ref{thm:continuous} uses averages with the radius $\delta=\nu/(1+2R)$ and lets $R\to+\infty$ for a fixed $\nu$. We use that
\begin{equation}\label{eq:kappa}
\frac1{\pi\delta}e^{-|x|/\delta}\le\kappa_\delta(x)\le\frac2{\pi\delta}e^{-|x|/\delta},\qquad\delta|\kappa_\delta'|+\delta^2|\kappa''_\delta|\le C\kappa_\delta .
\end{equation}

\begin{proposition}[Conditional density]\label{prop:conddens}
There are $\nu_0\in\oointerval01$ and $C$ such that, for every calibrated model and every $\delta\in\oointerval01$,
\[
\EE\biggl[\frac{q(t,x)^2}{(\kappa_\delta*q(t,\cdot))(x)}\biggr]\le C\,p(t,x)\qquad\text{for almost every }(t,x)\in[t_*,T]\times\R\text{ with }\delta\le\nu_0\,\ell(x).
\]
\end{proposition}
\begin{proof}
Fix $(t_0,\bar x)$ and $\delta\le\nu_0\ell$ with $\ell=\ell(\bar x)$, and let $M_u=(\kappa_\delta*q(u,\cdot))(\bar x)$. We test~\eqref{eq:SPDE} with $\kappa_\delta(\bar x-\cdot)$. By~\eqref{eq:kappa},
\begin{equation}\label{eq:M}
dM=M(a\,du+b\,dB_u),\quad d\Bigl(\frac1M\Bigr)=\frac1M\bigl((b^2-a)\,du-b\,dB_u\bigr),\qquad|a|\le C\delta^{-2},\ |b|\le C\delta^{-1}.
\end{equation}
By Jensen's inequality $1/M_u\le\EE[\kappa_\delta(X_u-\bar x)^{-1}\mid\cG'_T]$, which is integrable. For $i\ge0$ let $\lambda_i=2^{-i}\delta$ and
\[
n_i^2=\lambda_i^{-3}\,\EE\int_{t_0-\lambda_i^2}^{t_0}\frac1{M_u}\int e^{-3|y-\bar x|/\lambda_i}\,q(u,y)^2\,dy\,du .
\]
We write $\bar p=p(t_0,\bar x)$. By~\eqref{eq:p2} and Lemma~\ref{lem:market}, $\EE[M_u]\le C\bar p$ for $|u-t_0|\le5\delta^2$. We shall prove that
\begin{equation}\label{eq:telescope}
n_0\le C\bar p^{1/2},\qquad n_j\le C\bar p^{1/2}+C\sum_{i=1}^j\Bigl(\frac{\lambda_i}\ell\Bigr)^{\alpha}n_{i-1}\quad(j\ge1),
\end{equation}
where $\alpha$ is the exponent of Theorem~\ref{thm:regularity}, which we take smaller than the H\"older exponent of $\sigma$, so that it is also valid for $L=\sigma^2/V$. By induction, all the $n_j$ are finite. Since $\lambda_i/\ell\le2^{-i}\nu_0$, for $\nu_0$ small we obtain $n_j\le2C\bar p^{1/2}$ for all $j$. In the steps below, the weights contain the factor $1/M_u$, and \eqref{eq:weighted} is applied with the stopping argument described before Lemma~\ref{lem:pathlaw}.

\textit{Step 1: the largest scale.} Let $k(y)=\kappa_\delta(y-\bar x)$ and $\mathsf R_u(y)=\int_{-\infty}^yk\,q(u,\cdot)\in[0,M_u]$. With $\mathsf j=A_uL(u,\cdot)$, \eqref{eq:SPDE} gives
\[
d\mathsf R=\frac12\partial_y(k\,\mathsf j\,q)\,du+\mathsf e_1\,du-\rho\,(k\sqrt{\mathsf j}\,q+\mathsf e_2)\,dB_u,\qquad|\mathsf e_1|\le C(\delta^{-1}kq+\delta^{-2}M),\ |\mathsf e_2|\le C\delta^{-1}M .
\]
Let $w(y)=\exp(-\sqrt{1+|y-\bar x|^2/\delta^2})$. Formula~\eqref{eq:weighted} for $\frac1M\int w\mathsf R^2dy$ gives, with $\mathsf R\le M$,
\begin{align*}
\frac d{du}\,\EE\,\frac1M\int w\mathsf R^2\,dy&\le-(1-\rho^2)\,\EE\,\frac1M\int w\,\mathsf jk^2q^2\,dy+C\,\EE\,\frac1M\int w\bigl(\delta^{-1}Mkq+\delta^{-2}M^2\bigr)dy\\
&\le-c\,\EE\,\frac1M\int wk^2q^2\,dy+C\delta^{-1}\,\EE[M_u].
\end{align*}
We integrate over $[t_0-\delta^2,t_0]$. The initial value and the last term are at most $C\delta\bar p$, and $wk^2\ge c\,\delta^{-2}e^{-3|y-\bar x|/\delta}$. This is the first part of~\eqref{eq:telescope}.

\textit{Step 2: frozen coefficients.} For $i\ge1$ let $u_i=t_0-2\lambda_i^2$ and $\bar{\mathsf j}_u=A_uL(u,\bar x)$. Let $q^{(i)}$ be the solution on $[u_i,t_0]$ of~\eqref{eq:SPDE} with $\bar{\mathsf j}$ in place of $A_tL$ and with $q^{(i)}(u_i)=q(u_i)$. Since $\bar{\mathsf j}$ does not depend on the space variable, $q^{(i)}(u)=\mathsf S_{u_i,u}\,q(u_i)$, where
\begin{equation}\label{eq:S}
\mathsf S_{v,u}f(y)=\int f(y')\,\gamma_\Sigma(y-y'-\mathsf s)\,dy',\quad\Sigma=(1-\rho^2)\int_v^u\bar{\mathsf j}\,d\tau,\quad\mathsf s=\rho\int_v^u\sqrt{\bar{\mathsf j}}\,dB_\tau-\frac12\int_v^u\bar{\mathsf j}\,d\tau,
\end{equation}
and $\gamma_\Sigma$ is the centered Gaussian density with the variance $\Sigma$. Let $\mathsf u^{(i)}=q-q^{(i)}$, $F^{(i)}(u,y)=\int_{-\infty}^y\mathsf u^{(i)}(u,\cdot)\in[-1,1]$ and $w_i(y)=\exp(-2\sqrt{1+|y-\bar x|^2/\lambda_i^2})$. We claim that
\begin{equation}\label{eq:freeze}
\sup_{u\in[u_i,t_0]}\EE\,\frac1{M_u}\int w_i|F^{(i)}|^2dy+\EE\int_{u_i}^{t_0}\frac1{M_u}\int w_i|\mathsf u^{(i)}|^2dy\,du\le C\Bigl(\frac{\lambda_i}\ell\Bigr)^{2\alpha}\lambda_{i-1}^3\,n_{i-1}^2 .
\end{equation}
With $\mathsf f_1=(\mathsf j-\bar{\mathsf j})q$ and $\mathsf f_2=(\sqrt{\mathsf j}-\sqrt{\bar{\mathsf j}})q$,
\[
dF^{(i)}=\frac12(\partial_y+1)(\bar{\mathsf j}\,\mathsf u^{(i)}+\mathsf f_1)\,du-\rho\,(\sqrt{\bar{\mathsf j}}\,\mathsf u^{(i)}+\mathsf f_2)\,dB_u,\qquad F^{(i)}(u_i)=0 .
\]
By~\eqref{eq:weighted}, \eqref{eq:M}, $|w_i'|\le2w_i/\lambda_i$ and $\lambda_i\le\delta$,
\[
\frac d{du}\EE\,\frac1M\!\int w_i|F^{(i)}|^2\le-c\,\EE\,\frac1M\!\int w_i|\mathsf u^{(i)}|^2+C\,\EE\,\frac1M\!\int w_i(\mathsf f_1^2+\mathsf f_2^2)+C\lambda_i^{-2}\,\EE\,\frac1M\!\int w_i|F^{(i)}|^2 .
\]
The length of the time interval is $2\lambda_i^2$. By Theorem~\ref{thm:regularity}, $|\mathsf f_1|+|\mathsf f_2|\le C(|y-\bar x|/\ell)^\alpha q$, and $w_i(y)\,(|y-\bar x|/\ell)^{2\alpha}\le C(\lambda_i/\ell)^{2\alpha}e^{-3|y-\bar x|/\lambda_{i-1}}$ because $\lambda_{i-1}=2\lambda_i$. Since $[u_i,t_0]\subset[t_0-\lambda_{i-1}^2,t_0]$, Gronwall's lemma gives~\eqref{eq:freeze}.

\textit{Step 3: telescoping.} Let $j\ge1$ and $u\in[t_0-\lambda_j^2,t_0]$. The cocycle property of $\mathsf S$ gives
\[
q(u)=\mathsf S_{u_1,u}\,q(u_1)+\sum_{i=1}^{j-1}\mathsf S_{u_{i+1},u}\,\mathsf u^{(i)}(u_{i+1})+\mathsf u^{(j)}(u).
\]
We estimate the three parts in the norm of $n_j$. For the last part, \eqref{eq:freeze} gives $C(\lambda_j/\ell)^\alpha n_{j-1}$.

Let $i<j$, $v=u_{i+1}$ and $F=F^{(i)}(v)$. Then $u-v\ge\lambda_{i+1}^2$, the variance in~\eqref{eq:S} is comparable to $\lambda_i^2$, and an integration by parts and the Cauchy--Schwarz inequality give
\[
|\mathsf S_{v,u}\mathsf u^{(i)}(v)(y)|^2\le C\lambda_i^{-3}\,e^{3|\mathsf s|/\lambda_i}\int e^{-3|y-y'|/\lambda_i}\,|F(y')|^2dy' .
\]
Given $\cG'_v$, the variables $e^{3|\mathsf s|/\lambda_i}$ and $M_v/M_u$ have bounded second moments, since $u-v\le C\lambda_i^2\le C\delta^2$. Hence, with $\int e^{-3|y-\bar x|/\lambda_j+3|y-\bar x|/\lambda_i}dy\le C\lambda_j$,
\[
\lambda_j^{-3}\,\EE\int_{t_0-\lambda_j^2}^{t_0}\frac1{M_u}\int e^{-3|y-\bar x|/\lambda_j}|\mathsf S_{v,u}\mathsf u^{(i)}(v)|^2dy\,du\le C\lambda_i^{-3}\,\EE\,\frac1{M_v}\int e^{-3|y'-\bar x|/\lambda_i}|F(y')|^2dy' ,
\]
which is at most $C(\lambda_i/\ell)^{2\alpha}n_{i-1}^2$ by~\eqref{eq:freeze}.

For the first part, \eqref{eq:kappa} gives $\mathsf S_{u_1,u}q(u_1)(y)\le Ce^{(|\mathsf s|+|y-\bar x|)/\delta}M_{u_1}$. Since $\EE[M_u^{-1}M_{u_1}^2e^{2|\mathsf s|/\delta}]\le C\,\EE[M_{u_1}]\le C\bar p$ and $\lambda_j\le\delta/2$, its norm is at most $C\bar p^{1/2}$. This proves~\eqref{eq:telescope}.

\textit{Step 4: conclusion.} By~\eqref{eq:kappa}, $1/M_u\ge c\,e^{-|y-\bar x|/\delta}/(\kappa_\delta*q(u,\cdot))(y)$. Let $\mathsf k(u,y)=\EE[q^2/(\kappa_\delta*q)]$. Then, for all $j$,
\[
\lambda_j^{-3}\int_{t_0-\lambda_j^2}^{t_0}\int e^{-4|y-\bar x|/\lambda_j}\,\mathsf k(u,y)\,dy\,du\le C\,n_j^2\le C\,p(t_0,\bar x).
\]
For almost every $(t_0,\bar x)$, the left side converges to a positive multiple of $\mathsf k(t_0,\bar x)$ as $j\to+\infty$.
\end{proof}

\section{Comparison of two models}\label{sec:comparison}

\subsection{The circle and the weights}\label{ssec:circle}

Let $\cC$ be the circle with the center $\frac12(\am+\ap)$ and the radius $\frac12\ap$. It surrounds $[\am,\ap]$ at the distance $\frac12\am$, and $\operatorname{Re}z\ge\frac12\am$ on $\cC$. In this section and the next one, $\fint\dots|dz|$ is the mean over $\cC$ with respect to the length, that is, the integral divided by the length of $\cC$. If $f$ is analytic outside $\cC$ and in a neighborhood of $\cC$, and has the limit $f(\infty)$ at infinity, then
\begin{equation}\label{eq:mean}
\fint f(z)\,|dz|=f(\infty).
\end{equation}
For a probability measure $\mu$ on $[\am,\ap]$ and $z\in\cC$,
\begin{equation}\label{eq:halfplane}
c\le\Bigl|\int\varphi_z\,d\mu\Bigr|\le C .
\end{equation}
For the lower bound, the numbers $a-z$, $a\in[\am,\ap]$, form a compact segment that does not contain $0$. Hence there is $e_z\in\mathbb C$ with $|e_z|=1$ and $\operatorname{Re}(e_z(a-z)^{-1})\ge c$, uniformly in $z\in\cC$ by compactness.

We consider two calibrated models with the same scenario, the same $\sigma$ and the same $\rho$. Quantities of the two models have the index $1$ or $2$, which is written $(1)$ or $(2)$ if it is an upper index, and $\EE_i$ is the expectation in the model $i$. The density $p$ is common to the two models. Let $t_*>0$ and let $[s_0,s_1]\subset[t_*,T]$ be a time interval, called a window. Let $m^{(i)}_z$ and $g^{(i)}_z$ be the functions of Lemma~\ref{lem:frozen} for the model $i$ and the frozen variable $A_{s_0}$, and for $t\in[s_0,s_1[$ let
\[
\Phi_z(t,x)=\EE_1\Bigl[\frac{\ind_{\{X_t\le x\}}}{A_{s_0}-z}\Bigr]-\EE_2\Bigl[\frac{\ind_{\{X_t\le x\}}}{A_{s_0}-z}\Bigr],\qquad u_z=\partial_x\Phi_z .
\]
Since $\varphi_z(a)=1+\frac z{a-z}$ and the two models have the same density $p$, $m_z^{(1)}-m_z^{(2)}=z\,u_z$. Let
\[
\mathsf v(t,x)=p\,(V_1-V_2)=\mathsf v^0+\mathsf v^e,
\]
where $\mathsf v^0$ is the part with $A_{s_0}$ and $\mathsf v^e$ the part with $A_t-A_{s_0}$.

The weight of the energy contains averages of $m_z^{(2)}$ on a scale proportional to $1/(1+|x|)$, as in~\cite[Section~6]{Rubtsov2026b}.

For $R\ge1$ and $\nu\in\ocinterval01$ let $\delta=\nu/(1+2R)$, so that $\delta\le\nu\,\ell(x)$ for $|x|\le2R$. Let $\chi_R=\chi(\cdot/R)$ with a smooth function $\chi$ that is $1$ on $[-1,1]$ and $0$ outside $[-2,2]$, and let
\[
w(x)=\chi_R(x)^2e^{-\vartheta x^2},\qquad\tilde p=\kappa_\delta*p,\qquad\tilde m_z=\kappa_\delta*m_z^{(2)},\qquad w_z=\frac{w\,\tilde p}{|\tilde m_z|^2} .
\]
The constant $\vartheta$ is chosen once and for all so large that $e^{-\vartheta x^2}/p(t,x)\le Ce^{-x^2}$ for $t\in[t_*,T]$. We always take $\nu\le c$. By~\eqref{eq:halfplane} and Lemma~\ref{lem:market}, $w_z$ is then comparable to $w/p$ with constants that do not depend on $\nu$ and $R$. By Lemma~\ref{lem:frozen}, \eqref{eq:FP} and~\eqref{eq:kappa},
\begin{equation}\label{eq:weights}
|\partial_tw_z|\le C_\nu R^2w_z,\qquad|\partial_xw_z|\le C_\nu Rw_z+C\,\ind_{\{R\le|x|\le2R\}}\,e^{-x^2} .
\end{equation}
Here and below, $C_\nu$ may depend on $\nu$, and $c$ and $C$ do not.

\subsection{The energy on the circle}

Let
\begin{gather*}
E(t)=\frac12\fint\!\int w_z|\Phi_z|^2\,dx\,|dz|,\qquad\cD(t)=\fint\!\int w_z|u_z|^2\,dx\,|dz|,\\
\mathfrak d(t)=\int\frac wp\Bigl(|\mathsf v^e|^2+\fint|g_z^{(1)}-g_z^{(2)}|^2\,|dz|\Bigr)dx .
\end{gather*}

\begin{proposition}[Energy on the circle]\label{prop:energy1}
There are $c_0,\epsilon_0>0$ and $C$, and $C_\nu$ for each $\nu$, with the following property. If, for almost every $t\in[s_0,s_1[$ and $x\in[-2R,2R]$ and for $z\in\cC$,
\begin{equation}\label{eq:small}
\biggl|\frac{m_z^{(2)}(t,x)}{p(t,x)}-\frac{\tilde m_z(t,x)}{\tilde p(t,x)}\biggr|\le\epsilon_0,\qquad\EE_2\bigl[|A_t-A_{s_0}|\mid X_t=x\bigr]\le\epsilon_0,
\end{equation}
then $E'\le-c_0\cD+C\,\mathfrak d+C_\nu R^2E+C_\nu e^{-R^2}$ almost everywhere on $[s_0,s_1[$.
\end{proposition}
\begin{proof}
We integrate~\eqref{eq:frozen} for both models in $x$, subtract and divide by $z$:
\[
\partial_t\Phi_z=\frac12(\partial_x+1)\,\mathsf H_z,\qquad\mathsf H_z=L_1m_z^{(1)}-L_2m_z^{(2)}+L_1g_z^{(1)}-L_2g_z^{(2)} .
\]
Since $L_1-L_2=\sigma^2\frac{V_2-V_1}{V_1V_2}=-\frac{L_1}{V_2}\cdot\frac{\mathsf v}p$,
\begin{equation}\label{eq:Hz}
\mathsf H_z=zL_1u_z-\frac{L_1}{V_2}\,\frac{\mathsf v}p\,(m_z^{(2)}+g_z^{(2)})+L_1(g_z^{(1)}-g_z^{(2)}).
\end{equation}
All the functions $u_z$, $m_z^{(i)}$, $g_z^{(i)}$, $\mathsf v$ and $\mathsf H_z$ are bounded by $Cp$, and $\Phi_z$ is bounded. On bounded sets of $x$, $\Phi_z$ is therefore square integrable in time with values in $H^1$, and $\partial_t\Phi_z$ with values in the dual space $H^{-1}$. The weight $w_z$ is Lipschitz continuous in $t$ and $x$ and has a compact support. Hence $E$ is absolutely continuous, and by the duality of $H^1$ and $H^{-1}$, for almost every $t$,
\begin{equation}\label{eq:Eprime}
E'=-\frac12\operatorname{Re}\fint\!\int w_z\bar u_z\mathsf H_z+\frac12\operatorname{Re}\fint\!\int(w_z-\partial_xw_z)\bar\Phi_z\mathsf H_z+\frac12\fint\!\int\partial_tw_z\,|\Phi_z|^2 .
\end{equation}

\textit{The function $\mathsf v$.} The mean of $a\mapsto-z\varphi_z(a)=-z-\frac{z^2}{a-z}$ over $\cC$ is $a$, by~\eqref{eq:mean}. The term $-z$ does not contribute to the difference of the two models, so $\mathsf v^0=-\fint z^2u_z\,|dz|$. Hence
\begin{equation}\label{eq:g}
\int\frac wp\,\mathsf v^2\,dx\le C(\cD+\mathfrak d).
\end{equation}

\textit{The main terms.} The first term of~\eqref{eq:Hz} contributes $-\frac12\fint\int w_z\operatorname{Re}(z)L_1|u_z|^2\le-4c_0\cD$ to~\eqref{eq:Eprime} for some $c_0>0$. In the second term, we first replace $m_z^{(2)}$ by $\frac p{\tilde p}\tilde m_z$ and omit $g_z^{(2)}$. This gives
\[
\frac12\operatorname{Re}\int w\,\frac{L_1}{V_2}\,\mathsf v\;\fint\frac{\bar u_z}{\overline{\tilde m_z}}\,|dz|\;dx=0 .
\]
Indeed, for fixed $(t,x)$ the function $z\mapsto u_z/\tilde m_z$ is analytic outside $[\am,\ap]$, because $\tilde m_z$ has no zeros there. At infinity $\tilde m_z$ is of the order $z^{-1}$ and $u_z=O(z^{-2})$, since the two models have the same density $p$. Hence the quotient vanishes at infinity, and~\eqref{eq:mean} applies. This is the cancellation of Rubtsov~\cite{Rubtsov2026b}. By~\eqref{eq:small} and $|g_z^{(2)}|\le Cp\,\EE_2[|A_t-A_{s_0}|\mid X_t=x]$, the error is at most
\[
C\epsilon_0\fint\!\int w_z|u_z||\mathsf v|\,dx\,|dz|\le C\epsilon_0(\cD+\mathfrak d).
\]
The third term of~\eqref{eq:Hz} contributes at most $c_0\cD+C\mathfrak d$.

\textit{The other terms.} By~\eqref{eq:Hz} and~\eqref{eq:g}, $\fint\int w_z|\mathsf H_z|^2\le C(\cD+\mathfrak d)$. With~\eqref{eq:weights}, the second integral in~\eqref{eq:Eprime} is at most $c_0\cD+C\mathfrak d+C_\nu R^2E+C\int_{|x|\ge R}e^{-x^2}dx$, and the third one is at most $C_\nu R^2E$. We choose $\epsilon_0$ small.
\end{proof}

For a volatility that is constant in the window, $\mathfrak d=0$, and the second condition in~\eqref{eq:small} is empty. This is enough for Theorem~\ref{thm:dates}. In continuous time, $\mathfrak d$ has to be absorbed.

\subsection{The second energy}

Let $|\rho|<1$, and let the assumptions of Theorem~\ref{thm:continuous} hold. By Lemma~\ref{lem:SPDE}, the conditional densities $q_1$ and $q_2$ of the two models are functions of the scenario. We realize them on one probability space with one scenario and write $\EE$ for the expectation there. Then $\EE_i[\Upsilon;X_t\in dx]=\EE[\Upsilon\,q_i(t,x)]dx$ for every bounded $\cG'_T$-measurable variable $\Upsilon$. Let
\begin{gather*}
\mathsf u=q_1-q_2,\qquad F(t,x)=\int_{-\infty}^x\mathsf u(t,y)\,dy,\qquad\tilde q_2=\kappa_\delta*q_2,\qquad N=\tilde q_2+\tilde p,\\
e(t)=\frac12\,\EE\int\frac{wF^2}N\,dx,\qquad D(t)=\EE\int\frac{w\,\mathsf u^2}N\,dx .
\end{gather*}

\begin{lemma}[Second energy]\label{lem:energy2}
Let $\nu\le\nu_0$. There are $c_1>0$ and $C$, and $C_\nu$ for each $\nu$, such that
\[
e'\le-c_1D+C(\cD+\mathfrak d)+C_\nu R^2e+C_\nu e^{-R^2}\quad\text{on }[s_0,s_1[ .
\]
Moreover, with
\[
\eta\defeq\sup_{t\in[s_0,s_1[}\ \sup_{|x|\le2R}\frac{\EE[|A_t-A_{s_0}|^2N(t,x)]}{p(t,x)},
\]
\begin{equation}\label{eq:eta}
\mathfrak d\le C\eta D,\qquad\EE_2[|A_t-A_{s_0}|\mid X_t=x]\le C\eta^{1/4},\qquad E(s_0)\le C\,e(s_0).
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:SPDE},
\[
dF=\frac12(\partial_x+1)\bigl(A_tL_1\mathsf u+A_t(L_1-L_2)q_2\bigr)dt-\rho\bigl(\sqrt{A_tL_1}\,\mathsf u+\sqrt{A_t}(\sqrt{L_1}-\sqrt{L_2})q_2\bigr)dB_t .
\]
As in~\eqref{eq:M}, $dN=N(a\,dt+b\,dB_t)$ with $|a|\le C\delta^{-2}$ and $|b|\le C\delta^{-1}$, and $|\partial_xN|\le C\delta^{-1}N$. On $[-2R,2R]$, $1/N\le1/\tilde p$ is bounded, so that~\eqref{eq:weighted} applies to $\int wF^2/N$. It gives, with Young's inequality,
\[
e'\le-\frac{1-\rho^2}4\,\EE\int\frac wN\,A_tL_1\,\mathsf u^2+C\,\EE\int\frac wN\,(L_1-L_2)^2q_2^2+C_\nu R^2e+C_\nu e^{-R^2}.
\]
The last term comes from the derivative of $\chi_R$. It is bounded by $C\int_{|x|\ge R}e^{-\vartheta x^2}\EE[(q_1+q_2)|F|/N]\,dx$ with $|F|\le1$, $N\ge\tilde p$ and $\EE[q_i]=p$. By Proposition~\ref{prop:conddens}, $\EE[q_2^2/N]\le\EE[q_2^2/\tilde q_2]\le Cp$ for $|x|\le2R$. Since $|L_1-L_2|\le C|\mathsf v|/p$, the second term is at most $C\int\frac wp\mathsf v^2\le C(\cD+\mathfrak d)$ by~\eqref{eq:g}.

For~\eqref{eq:eta}, $g_z^{(1)}-g_z^{(2)}=\EE[\frac{A_t-A_{s_0}}{A_{s_0}-z}\,\mathsf u]$ and $\mathsf v^e=\EE[(A_t-A_{s_0})\mathsf u]$. By the Cauchy--Schwarz inequality, their squares are at most $C\,\EE[|A_t-A_{s_0}|^2N]\,\EE[\mathsf u^2/N]\le C\eta\,p\,\EE[\mathsf u^2/N]$. This is the first inequality. By Proposition~\ref{prop:conddens} and since $A$ is bounded,
\[
p\,\EE_2[|A_t-A_{s_0}|^2\mid X_t=x]=\EE[|A_t-A_{s_0}|^2q_2]\le\EE[|A_t-A_{s_0}|^4\,\tilde q_2]^{1/2}\,\EE[q_2^2/\tilde q_2]^{1/2}\le C\eta^{1/2}p .
\]
Finally, $\Phi_z=\EE[F/(A_{s_0}-z)]$ gives $|\Phi_z|^2\le C\,\EE[N]\,\EE[F^2/N]$, and $\EE[N]=2\tilde p$.
\end{proof}

\section{Proofs of the main theorems}\label{sec:proofs}

\subsection{Proof of Theorem~\ref{thm:dates}}

We show by induction over $k$ that the joint law of the scenario and of the price path on $[0,t_k]$ is the same in two calibrated models. For $k=0$ this is clear. Suppose that it holds for $k<n$.

\textit{Step 1: the function $V$ in the period $[t_k,t_{k+1}[$.} For $k=0$, $V=A_0$ in both models. Let $k\ge1$ and $t_*=t_1/2$. By induction, $(X_{t_k},A_k)$ has the same law in both models. We apply Proposition~\ref{prop:energy1} to the window $[t_k,t_{k+1}[$ with $s_0=t_k$. Since $A_t=A_k$, $\mathfrak d=0$ and $m^{(2)}_z/p=G_z^{(2)}$, the function $G_z$ of the second model. By Proposition~\ref{prop:period} and Lemma~\ref{lem:market}, $\tilde m_z/\tilde p$ is an average of $m_z^{(2)}/p$ with exponential weights at the scale $\delta\le\nu\,\ell(x)$, and the first condition in~\eqref{eq:small} holds for small $\nu$, which we fix now. Since $E(t_k)=0$,
\[
E(t)\le C\,e^{CR^2(t-t_k)-R^2}\qquad(t_k\le t<t_{k+1}).
\]
Let $t-t_k\le T'=1/(2C)$ and $R_0>0$. For $|x|\le R_0\le R$ the weight $w_z$ is at least $c\,e^{-\vartheta R_0^2}$ with a constant $c$ that does not depend on $R$. Hence $\fint\int_{|x|\le R_0}|\Phi_z(t,x)|^2\,dx\,|dz|$ tends to $0$ as $R\to+\infty$. Since $\Phi_z$ does not depend on $R$, $\Phi_z(t,\cdot)=0$ for $z\in\cC$, and $(X_t,A_k)$ has the same law in both models for these $t$. The constant $C$ does not depend on the starting point of the argument. We repeat it from $t_k+T'$ on and obtain the whole period after finitely many steps. In particular, $V_1=V_2$ on $[t_k,t_{k+1}[$.

\textit{Step 2: the law of the paths.} For $|\rho|<1$ the claim for $k+1$ follows from Lemma~\ref{lem:pathlaw}, applied to the time interval $[0,t_{k+1}]$ with $s=t_k$. Let $|\rho|=1$, and let $L$ be the common function in the period. It has a continuous version by Proposition~\ref{prop:period}, or because $V=A_0$ for $k=0$. By Lemma~\ref{lem:BM}, $(W_t-W_{t_k})_{t\ge t_k}$ is a Brownian motion for $\cF_t\vee\widehat\cH$. Conditionally on $\cF_{t_k}\vee\widehat\cH$, $A_k$ is a constant, and $X$ is a solution on $[t_k,t_{k+1}]$ of
\[
dX_t=\sqrt{A_kL(t,X_t)}\,dW_t-\tfrac12A_kL(t,X_t)\,dt .
\]
The coefficients are bounded, and the diffusion coefficient is continuous and bounded away from zero. The law of a weak solution is therefore unique~\cite[Chapter~7]{StroockVaradhan1979}, and the conditional law of the path is a function of $X_{t_k}$ and $A_k$ which is the same in both models. Since $dW=(A_kL)^{-1/2}(dX+\frac12A_kL\,dt)$, the increments of $W=\rho B$ are a function of $A_k$ and of the path of $X$. By induction and by Definition~\ref{def:calibrated}(a), the joint law of the whole scenario and of the price path on $[0,t_k]$ is the same in both models. Hence the same is true for the joint law of $X$ and $B$ on $[0,t_{k+1}]$ and of a random element that generates $\widehat\cH$. The scenario on $[0,t_{k+1}]$ is a function of $B$ on this interval and of this random element, and the claim for $k+1$ follows.\qed

\subsection{Proof of Theorem~\ref{thm:continuous}}

Consider two calibrated models for which the joint law of the scenario and of the price path on $[0,t_*]$ is the same. We cover $[t_*,T]$ by short windows.

\textit{Step 1: the parameters.} We choose first $\nu$, then $\lambda$, then $h_0$, and finally let $R\to+\infty$. The windows are
\[
[s_n,s_{n+1}[,\qquad s_n=t_*+nh,\qquad h=h_0R^{-2},
\]
and $s_n$ takes the place of $s_0$ in Section~\ref{sec:comparison}. We claim that, for fixed $\nu$, for $h_0\le h_0(\nu)$ and $R\ge R(\nu,h_0)$, the quantity $\eta$ of Lemma~\ref{lem:energy2} satisfies
\begin{equation}\label{eq:etabound}
\eta\le C_\nu\,h^{2H'}\le C_\nu\,h_0^{2H'}\qquad\text{in every window.}
\end{equation}
The part of $N$ that is equal to $\tilde p$ contributes $C\,\EE[|A_t-A_{s_n}|^2]\le Ch^{2H}$ by~\eqref{eq:H3} and~\eqref{eq:var}. For the other part, let $|x|\le2R$ and $x_j=x+j\delta$ for $j\in\Z$. By~\eqref{eq:kappa},
\[
\EE\bigl[|A_t-A_{s_n}|^2\,\tilde q_2(t,x)\bigr]\le\frac C\delta\sum_{j\in\Z}e^{-|j|}\;\EE_2\bigl[|A_t-A_{s_n}|^2\ind_{\{|X_t-x_j|\le\delta\}}\bigr].
\]
If $|j|\delta\le(1+2R)(\frac1\nu-1)$, then $1+|x_j|\le(1+2R)/\nu=1/\delta$. In this case $\sqrt h\le\delta\le\ell(x_j)$ and $h(1+|x_j|)^2\le h\delta^{-2}\le1$ if $h_0\le\nu^2/9$, and Lemma~\ref{lem:increments} bounds the expectation by $Ch^{2H'}\delta\,p(t,x_j)$. By~\eqref{eq:p2} and since $\delta\le\nu\ell(x)$ with $\nu$ small, the sum of these terms is at most $Ch^{2H'}p(t,x)$. The other terms have $|j|\ge(1+2R)^2/(2\nu^2)$ if $\nu\le\frac12$. Their sum is at most $C\delta^{-1}e^{-(1+2R)^2/(2\nu^2)}$. Since $p(t,x)\ge C^{-1}e^{-4CR^2}$, it is at most $h^{2H'}p(t,x)$ if $\nu$ is small and $R\ge R(\nu,h_0)$. This proves~\eqref{eq:etabound}.

\textit{Step 2: the conditions~\eqref{eq:small}.} The second one follows from~\eqref{eq:eta} and~\eqref{eq:etabound} if $h_0$ is small. For the first one, we compare $m_z^{(2)}/p=\EE_2[\varphi_z(A_{s_n})\mid X_t=x]$ with $G^{(2)}_z(t,x)$. The difference is at most $C\,\EE_2[|A_t-A_{s_n}|\mid X_t=x]\le C\eta^{1/4}$. The averages of the two functions with the weights $\kappa_\delta(x-y)p(t,y)/\tilde p(t,x)$ differ by at most
\[
C\,\frac{\EE[|A_t-A_{s_n}|\,\tilde q_2(t,x)]}{\tilde p(t,x)}\le C\eta^{1/2}.
\]
By Theorem~\ref{thm:regularity}, $G_z^{(2)}$ differs from its average by at most $C\nu^\alpha$. We fix $\nu$ such that $C\nu^\alpha\le\frac12\epsilon_0$ and that the previous requirements hold, and then take $h_0$ small.

\textit{Step 3: one window.} Let $E_\lambda=E+\lambda e$. Proposition~\ref{prop:energy1}, Lemma~\ref{lem:energy2} and $\mathfrak d\le C\eta D$ give
\[
E_\lambda'\le-(c_0-C\lambda)\cD-\bigl(\lambda c_1-C\eta(1+\lambda)\bigr)D+C_\nu R^2E_\lambda+C_\nu e^{-R^2} .
\]
We choose $\lambda=c_0/(2C)$ and then $h_0$ so small that $C\eta(1+\lambda)\le\frac12\lambda c_1$. Then $E_\lambda'\le C_\nu R^2E_\lambda+C_\nu e^{-R^2}$.

\textit{Step 4: change of window.} The function $e$ does not depend on the frozen variable and is continuous in time. At the beginning of a new window $E$ is defined with a new frozen variable and a new weight $w_z$. By~\eqref{eq:eta}, its new value is at most $Ce$. Hence $E_\lambda$ is multiplied by at most $C_3=1+C/\lambda$. At the time $t_*$, $q_1=q_2$ by assumption, and $E_\lambda(t_*)=0$. Until the time $t_*+T'$ there are at most $1+T'R^2/h_0$ windows. Therefore
\[
E_\lambda(t)\le C'\exp\bigl(C'R^2T'-R^2\bigr)\quad(t_*\le t\le t_*+T'),\qquad C'=C'(\nu,\lambda,h_0).
\]
Let $T'=1/(2C')$ and $R_0>0$. We let $R\to+\infty$ with fixed $\nu,\lambda,h_0$. For $R\ge R_0$, the weight $w$ is bounded below on $[-R_0,R_0]$ by a constant that does not depend on $R$. Since $\EE[N]=2\tilde p\le C$,
\[
\EE\int_{|x|\le R_0}|F|\,dx\le\Bigl(\EE\int\frac{wF^2}N\,dx\Bigr)^{1/2}\Bigl(\int_{|x|\le R_0}\frac{2\tilde p}w\,dx\Bigr)^{1/2}\le C(R_0)\,e(t)^{1/2}\longrightarrow0 .
\]
The left side does not depend on $R$, so that $F=0$. Thus $q_1=q_2$ and $V_1=V_2$ on $[t_*,t_*+T']$. Since $T'$ depends only on the constants for $t_*$, we can repeat the argument and obtain $q_1=q_2$ and $V_1=V_2$ on $[t_*,T]$. The first claim of the theorem follows from Lemma~\ref{lem:pathlaw} with $s=t_*$.

\textit{Step 5: a deterministic first period.} If $A$ is deterministic on $[0,t_1]$, then $V(t,\cdot)=A_t$ for almost every $t\le t_1$ in every calibrated model. Lemma~\ref{lem:pathlaw}, applied to the interval $[0,t_1]$ with $s=0$, shows that the joint law of the scenario and of the price path on $[0,t_1]$ is the same in two calibrated models. The first claim holds with $t_*=t_1$ if $t_1<T$, and there is nothing else to prove if $t_1\ge T$.\qed

\subsection{Proof of Theorem~\ref{thm:synthesis}}

Existence is Theorem~\ref{thm:companion}(i), and uniqueness is Theorem~\ref{thm:continuous} or~\ref{thm:dates}. In~\cite{PortierParticle} the filtration $(\cF_t)$ need not be complete and right-continuous. If it is not, we replace it by its usual augmentation. Since $(\cG_t)$ is right-continuous, Definition~\ref{def:calibrated}(a) remains true, and the law of $(X,\omega)$ does not change. Hence uniqueness holds in the sense of~\cite{PortierParticle} too. The price of a payoff is then a function of the law of the model. Part~(iii) is Theorem~\ref{thm:companion}(ii).

For part~(ii), let $X^n$ be the price, $V_n$ the conditional mean and $p_n$ the market density for $\sigma_n$. The scenario $\omega$ has the same law for all $n$. Since the constants in (H1) do not depend on $n$, $\sigma_n\to\sigma$ locally uniformly.

\textit{Step 1: compactness.} By Theorem~\ref{thm:regularity}, or by Proposition~\ref{prop:period} in each period, the functions $V_n$ have versions that are H\"older continuous on $[t_*,T]\times[-R,R]$, respectively on $[t_k,t_{k+1}[\,\times[-R,R]$ for $k\ge1$, and for $k=n'-1$ on $[t_{n'-1},T]\times[-R,R]$, where $n'$ is the number of periods, with constants that do not depend on $n$. In the first period, in which $A$ is deterministic, $V_n(t,\cdot)=A_t$. The coefficients of $X^n$ are bounded, so the laws of $(X^n,\omega)$ are tight. Every subsequence has therefore a further subsequence along which $V_n\to V_*$ uniformly on these sets, and $(X^n,\omega)$ converges in law to some $(X,\omega)$. Since the law of $\omega$ is fixed, $\EE[f(X^n,\omega)]\to\EE[f(X,\omega)]$ for every bounded function $f$ that is measurable and continuous in the path~\cite{JacodMemin1981}.

\textit{Step 2: the limit is a calibrated model.} Let $(\cF_t)$ be the complete and right-continuous filtration generated by $X$ and $(\cG_t)$. Let $\Upsilon$ be a bounded continuous function of the path on $[0,t]$, let $\theta$ be bounded and $\cG_t$-measurable, and let $\Psi$ be a bounded function of $\omega$. Then $\EE[\Psi\theta\Upsilon(X^n)]=\EE[\EE[\Psi\mid\cG_t]\,\theta\Upsilon(X^n)]$, and this identity passes to the limit. The filtration $(\cG_t)$ is right-continuous up to null sets, because it is generated by two independent filtrations with this property. Hence Definition~\ref{def:calibrated}(a) follows. Let $L_*=\sigma^2/V_*$ and $c_t=A_tL_*(t,X_t)$. For $f\in C_c^\infty(\R^2)$, It\^o's formula for $f(X^n_t,W_t)$ shows that, for $s<t$,
\[
\EE\Bigl[\theta\Upsilon(X^n)\Bigl(f(X^n_t,W_t)-f(X^n_s,W_s)-\int_s^t\bigl(\tfrac12c^n_u(f_{xx}-f_x)+\sqrt{c^n_u}f_{xw}+\tfrac12f_{ww}\bigr)(X^n_u,W_u)\,du\Bigr)\Bigr]=0,
\]
where $\theta$ and $\Upsilon$ are now taken at the time $s$ and $c^n_u=A_u\sigma_n^2(u,X^n_u)/V_n(u,X^n_u)$. For almost every $u$, $\sigma_n^2/V_n\to L_*$ locally uniformly in $x$, and $L_*(u,\cdot)$ is continuous. Hence the identity holds in the limit for $(X,\omega)$ and $c$. Therefore $X+\frac12\int c\,du$ is a continuous local martingale with the bracket $\int c\,du$, and its bracket with $W$ is $\int\sqrt c\,du$. The local martingale $X+\frac12\int c\,du-\int\sqrt c\,dW$ has zero quadratic variation, and it is constant. This is equation~\eqref{eq:model} with $V_*$. Finally, for a bounded continuous function $f$ and almost every $t$, $\EE[A_tf(X^n_t)]=\EE[V_n(t,X^n_t)f(X^n_t)]$ converges to $\EE[A_tf(X_t)]=\EE[V_*(t,X_t)f(X_t)]$, so that $V_*(t,X_t)=\EE[A_t\mid X_t]$.

\textit{Step 3: conclusion.} By uniqueness, the limit is the law of the calibrated model for $\sigma$, and $V_*=V$. It does not depend on the subsequence, and the whole sequence converges. The claim on the prices follows from the continuous mapping theorem.\qed

\section{Illustration}\label{sec:numerics}

By Theorem~\ref{thm:dates}, equation~\eqref{eq:model} has one solution if the volatility is updated at dates, so that an iteration which converges to a solution must have the same limit for every starting point. We illustrate this with a time discretization of the equation and two opposite guesses. The market has the local volatility
\[
\sigma(t,x)=0.2\,\bigl(1-\tfrac12\tanh(2x)\bigr)+0.05\,e^{-4t},\qquad T=1,\quad x_0=0.
\]
The volatility is that of a one-factor Bergomi model with the parameter $2.5$ for the volatility of the variance and the mean reversion $1$. Its square starts at $1$. It is updated every month, and its square is capped at $\am=0.1$ and $\ap=10$. Hence $r=100$, and the largest volatility is ten times the smallest one. Given a function $V$, we simulate $2\times10^5$ paths of~\eqref{eq:model} with ten time steps per month. From these paths we compute the next function $V$ at the nodes of a grid with the spacing $0.0125$. It is the quotient of two sums over the paths, with Gaussian weights of the standard deviation $0.031$ in $x$. Where the weights of less than about twenty paths contribute, we extend the function by a constant. We show the function $V(t,\cdot)$ at the last time step $t=1-\frac1{120}$. We start once from $V=\am$ and once from $V=\ap$, and we use the same random numbers in all iterations.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}
\begin{axis}[width=0.5\textwidth,height=6.4cm,ymode=log,xmin=0.6,xmax=9.4,ymin=0.00001,ymax=30,
 xlabel={iteration},ylabel={largest difference},
 xtick={1,2,3,4,5,6,7,8,9},ytick={0.0001,0.001,0.01,0.1,1,10},
 axis line style={black!60},tick style={black!60},grid=major,grid style={black!10},minor tick style={draw=none},
 tick label style={font=\footnotesize},label style={font=\small},
 legend style={at={(0.5,1.03)},anchor=south,draw=none,fill=none,font=\footnotesize},legend columns=3,legend cell align=left,
 every axis plot/.append style={line width=1.1pt,mark size=2.2pt}]
\addplot[draw=oursc,mark=*,mark options={fill=oursc,draw=white,line width=0.4pt}] coordinates {(1,8.9099) (2,5.4619) (3,2.2466) (4,0.59651) (5,0.079443) (6,0.022379) (7,0.005554) (8,0.00079096) (9,8.8071e-05)};\addlegendentry{$\rho=-1$}
\addplot[draw=soac,mark=square*,mark options={fill=soac,draw=white,line width=0.4pt}] coordinates {(1,8.3851) (2,4.7983) (3,1.6324) (4,0.45444) (5,0.079405) (6,0.0093946) (7,0.0024405) (8,0.00057447) (9,9.4787e-05)};\addlegendentry{$\rho=-0.7$}
\addplot[draw=thirdc,mark=triangle*,mark options={fill=thirdc,draw=white,line width=0.4pt}] coordinates {(1,8.2161) (2,4.2939) (3,1.2316) (4,0.16916) (5,0.032123) (6,0.0089097) (7,0.00095438) (8,0.00010698) (9,2.3722e-05)};\addlegendentry{$\rho=1$}
\end{axis}
\end{tikzpicture}\hfill
\begin{tikzpicture}
\begin{axis}[width=0.5\textwidth,height=6.4cm,ymode=log,xmin=-0.74,xmax=0.45,ymin=0.2,ymax=12,
 xlabel={log price $x$},ylabel={$V(t,x)$ for $\rho=-0.7$},
 ytick={0.2,0.5,1,2,5,10},yticklabels={0.2,0.5,1,2,5,10},
 axis line style={black!60},tick style={black!60},grid=major,grid style={black!10},minor tick style={draw=none},
 tick label style={font=\footnotesize},label style={font=\small},
 legend style={at={(0.45,1.03)},anchor=south,draw=none,fill=none,font=\scriptsize},legend columns=2,legend cell align=left]
\addplot[draw=soac,line width=0.9pt,densely dashed] coordinates {(-0.7125,9.3176) (-0.7,9.2092) (-0.6875,9.1383) (-0.675,9.1227) (-0.6625,9.1618) (-0.65,9.2312) (-0.6375,9.2948) (-0.625,9.3209) (-0.6125,9.2941) (-0.6,9.2103) (-0.5875,9.0772) (-0.575,8.9114) (-0.5625,8.7336) (-0.55,8.5652) (-0.5375,8.4215) (-0.525,8.3089) (-0.5125,8.224) (-0.5,8.1591) (-0.4875,8.105) (-0.475,8.0525) (-0.4625,7.9953) (-0.45,7.9291) (-0.4375,7.8508) (-0.425,7.7618) (-0.4125,7.6658) (-0.4,7.5639) (-0.3875,7.4524) (-0.375,7.3237) (-0.3625,7.1729) (-0.35,7) (-0.3375,6.8075) (-0.325,6.6017) (-0.3125,6.389) (-0.3,6.1758) (-0.2875,5.9655) (-0.275,5.7574) (-0.2625,5.5456) (-0.25,5.3215) (-0.2375,5.0768) (-0.225,4.807) (-0.2125,4.5129) (-0.2,4.1999) (-0.1875,3.8763) (-0.175,3.5516) (-0.1625,3.2336) (-0.15,2.9273) (-0.1375,2.6342) (-0.125,2.3543) (-0.1125,2.0874) (-0.1,1.8346) (-0.0875,1.5982) (-0.075,1.3816) (-0.0625,1.1879) (-0.05,1.019) (-0.0375,0.87518) (-0.025,0.75535) (-0.0125,0.65735) (0,0.57855) (0.0125,0.51625) (0.025,0.46792) (0.0375,0.43131) (0.05,0.40457) (0.0625,0.38631) (0.075,0.37568) (0.0875,0.37246) (0.1,0.37718) (0.1125,0.39127) (0.125,0.41734) (0.1375,0.45905) (0.15,0.52065) (0.1625,0.6052) (0.175,0.7108) (0.1875,0.82602) (0.2,0.92966) (0.2125,0.99691) (0.225,1.0172) (0.2375,0.99834) (0.25,0.99834) (0.2625,0.99834) (0.275,0.99834) (0.2875,0.99834) (0.3,0.99834) (0.3125,0.99834) (0.325,0.99834) (0.3375,0.99834) (0.35,0.99834) (0.3625,0.99834) (0.375,0.99834) (0.3875,0.99834) (0.4,0.99834) (0.4125,0.99834) (0.425,0.99834)};\addlegendentry{from $10$, iteration 1}
\addplot[draw=soac,line width=1.2pt] coordinates {(-0.7125,7.9044) (-0.7,7.8209) (-0.6875,7.7344) (-0.675,7.6331) (-0.6625,7.5116) (-0.65,7.3712) (-0.6375,7.2192) (-0.625,7.0602) (-0.6125,6.8948) (-0.6,6.7208) (-0.5875,6.538) (-0.575,6.351) (-0.5625,6.1657) (-0.55,5.9841) (-0.5375,5.8026) (-0.525,5.6133) (-0.5125,5.4088) (-0.5,5.1838) (-0.4875,4.9377) (-0.475,4.6741) (-0.4625,4.4018) (-0.45,4.1322) (-0.4375,3.8757) (-0.425,3.6373) (-0.4125,3.4168) (-0.4,3.2106) (-0.3875,3.0155) (-0.375,2.8299) (-0.3625,2.6536) (-0.35,2.487) (-0.3375,2.3305) (-0.325,2.1832) (-0.3125,2.0438) (-0.3,1.9107) (-0.2875,1.7832) (-0.275,1.6617) (-0.2625,1.5472) (-0.25,1.4407) (-0.2375,1.3425) (-0.225,1.2522) (-0.2125,1.1687) (-0.2,1.0907) (-0.1875,1.0172) (-0.175,0.94779) (-0.1625,0.88252) (-0.15,0.82179) (-0.1375,0.76601) (-0.125,0.71532) (-0.1125,0.66957) (-0.1,0.6284) (-0.0875,0.59136) (-0.075,0.55792) (-0.0625,0.52759) (-0.05,0.50003) (-0.0375,0.47503) (-0.025,0.45243) (-0.0125,0.43195) (0,0.41323) (0.0125,0.39599) (0.025,0.38013) (0.0375,0.36571) (0.05,0.35277) (0.0625,0.34123) (0.075,0.33083) (0.0875,0.32135) (0.1,0.31265) (0.1125,0.30469) (0.125,0.29743) (0.1375,0.29074) (0.15,0.28452) (0.1625,0.2788) (0.175,0.27372) (0.1875,0.26955) (0.2,0.26649) (0.2125,0.26461) (0.225,0.26384) (0.2375,0.26411) (0.25,0.2654) (0.2625,0.26779) (0.275,0.2715) (0.2875,0.27681) (0.3,0.28397) (0.3125,0.29319) (0.325,0.30456) (0.3375,0.31796) (0.35,0.33315) (0.3625,0.34993) (0.375,0.36829) (0.3875,0.38845) (0.4,0.41092) (0.4125,0.43662) (0.425,0.467)};\addlegendentry{from $10$, iteration 3}
\addplot[draw=oursc,line width=0.9pt,densely dashed] coordinates {(-0.7125,1.0212) (-0.7,1.0097) (-0.6875,0.99547) (-0.675,0.9792) (-0.6625,0.96282) (-0.65,0.94898) (-0.6375,0.93983) (-0.625,0.93581) (-0.6125,0.93491) (-0.6,0.93372) (-0.5875,0.92949) (-0.575,0.92139) (-0.5625,0.91081) (-0.55,0.90019) (-0.5375,0.89129) (-0.525,0.88432) (-0.5125,0.87814) (-0.5,0.87119) (-0.4875,0.86234) (-0.475,0.85131) (-0.4625,0.83837) (-0.45,0.82454) (-0.4375,0.81139) (-0.425,0.80052) (-0.4125,0.79268) (-0.4,0.78717) (-0.3875,0.78217) (-0.375,0.77555) (-0.3625,0.76636) (-0.35,0.75502) (-0.3375,0.74258) (-0.325,0.72998) (-0.3125,0.71732) (-0.3,0.70444) (-0.2875,0.69148) (-0.275,0.67918) (-0.2625,0.66836) (-0.25,0.65954) (-0.2375,0.65243) (-0.225,0.64616) (-0.2125,0.63977) (-0.2,0.63268) (-0.1875,0.62496) (-0.175,0.61697) (-0.1625,0.60907) (-0.15,0.60121) (-0.1375,0.59323) (-0.125,0.58506) (-0.1125,0.57671) (-0.1,0.56819) (-0.0875,0.55923) (-0.075,0.54944) (-0.0625,0.53852) (-0.05,0.52662) (-0.0375,0.51436) (-0.025,0.50264) (-0.0125,0.49223) (0,0.48346) (0.0125,0.47612) (0.025,0.46958) (0.0375,0.46314) (0.05,0.45639) (0.0625,0.44941) (0.075,0.44251) (0.0875,0.43597) (0.1,0.42977) (0.1125,0.42367) (0.125,0.41739) (0.1375,0.41093) (0.15,0.40461) (0.1625,0.39881) (0.175,0.39363) (0.1875,0.38884) (0.2,0.38403) (0.2125,0.3789) (0.225,0.37346) (0.2375,0.36805) (0.25,0.36308) (0.2625,0.35881) (0.275,0.35519) (0.2875,0.35181) (0.3,0.34818) (0.3125,0.34395) (0.325,0.33917) (0.3375,0.33428) (0.35,0.3299) (0.3625,0.32643) (0.375,0.32404) (0.3875,0.32257) (0.4,0.32171) (0.4125,0.32104) (0.425,0.32019)};\addlegendentry{from $0.1$, iteration 1}
\addplot[draw=oursc,line width=1.2pt] coordinates {(-0.7125,6.3995) (-0.7,6.2382) (-0.6875,6.1078) (-0.675,6.0007) (-0.6625,5.8985) (-0.65,5.7859) (-0.6375,5.6566) (-0.625,5.5123) (-0.6125,5.3576) (-0.6,5.1951) (-0.5875,5.0236) (-0.575,4.8389) (-0.5625,4.6382) (-0.55,4.4246) (-0.5375,4.2088) (-0.525,4.0043) (-0.5125,3.8201) (-0.5,3.6576) (-0.4875,3.5122) (-0.475,3.3769) (-0.4625,3.2459) (-0.45,3.1164) (-0.4375,2.9877) (-0.425,2.861) (-0.4125,2.7372) (-0.4,2.6173) (-0.3875,2.5015) (-0.375,2.3899) (-0.3625,2.2823) (-0.35,2.1783) (-0.3375,2.0771) (-0.325,1.9783) (-0.3125,1.8815) (-0.3,1.7867) (-0.2875,1.6941) (-0.275,1.6036) (-0.2625,1.5156) (-0.25,1.4307) (-0.2375,1.3499) (-0.225,1.2735) (-0.2125,1.2018) (-0.2,1.1344) (-0.1875,1.0709) (-0.175,1.0106) (-0.1625,0.9529) (-0.15,0.89751) (-0.1375,0.8445) (-0.125,0.79398) (-0.1125,0.74602) (-0.1,0.7006) (-0.0875,0.65786) (-0.075,0.6181) (-0.0625,0.58168) (-0.05,0.54871) (-0.0375,0.51906) (-0.025,0.49237) (-0.0125,0.46827) (0,0.44636) (0.0125,0.42637) (0.025,0.40808) (0.0375,0.39146) (0.05,0.37655) (0.0625,0.36334) (0.075,0.3516) (0.0875,0.34093) (0.1,0.33091) (0.1125,0.32132) (0.125,0.31223) (0.1375,0.3039) (0.15,0.29657) (0.1625,0.29042) (0.175,0.28547) (0.1875,0.28167) (0.2,0.27891) (0.2125,0.27701) (0.225,0.27581) (0.2375,0.27527) (0.25,0.2756) (0.2625,0.27721) (0.275,0.28052) (0.2875,0.28573) (0.3,0.29281) (0.3125,0.30161) (0.325,0.312) (0.3375,0.32392) (0.35,0.33738) (0.3625,0.35249) (0.375,0.36958) (0.3875,0.38947) (0.4,0.41372) (0.4125,0.44448) (0.425,0.48411)};\addlegendentry{from $0.1$, iteration 3}
\addplot[draw=black,line width=1pt,densely dotted] coordinates {(-0.7125,7.4905) (-0.7,7.3581) (-0.6875,7.208) (-0.675,7.0349) (-0.6625,6.8401) (-0.65,6.6345) (-0.6375,6.4347) (-0.625,6.2521) (-0.6125,6.0855) (-0.6,5.9239) (-0.5875,5.7541) (-0.575,5.5672) (-0.5625,5.3592) (-0.55,5.1293) (-0.5375,4.8795) (-0.525,4.6175) (-0.5125,4.3557) (-0.5,4.1075) (-0.4875,3.8814) (-0.475,3.6784) (-0.4625,3.4932) (-0.45,3.3192) (-0.4375,3.1519) (-0.425,2.9901) (-0.4125,2.8346) (-0.4,2.6864) (-0.3875,2.5458) (-0.375,2.4126) (-0.3625,2.2871) (-0.35,2.1689) (-0.3375,2.057) (-0.325,1.9496) (-0.3125,1.8448) (-0.3,1.7415) (-0.2875,1.6403) (-0.275,1.543) (-0.2625,1.4515) (-0.25,1.3667) (-0.2375,1.2882) (-0.225,1.2149) (-0.2125,1.1455) (-0.2,1.0793) (-0.1875,1.0159) (-0.175,0.9554) (-0.1625,0.89792) (-0.15,0.84361) (-0.1375,0.79244) (-0.125,0.74428) (-0.1125,0.69907) (-0.1,0.65692) (-0.0875,0.61813) (-0.075,0.58295) (-0.0625,0.55133) (-0.05,0.52287) (-0.0375,0.49705) (-0.025,0.47339) (-0.0125,0.45162) (0,0.43158) (0.0125,0.41322) (0.025,0.39649) (0.0375,0.38141) (0.05,0.36793) (0.0625,0.35592) (0.075,0.34503) (0.0875,0.33487) (0.1,0.32516) (0.1125,0.31584) (0.125,0.30711) (0.1375,0.29925) (0.15,0.29245) (0.1625,0.2868) (0.175,0.28221) (0.1875,0.27851) (0.2,0.27548) (0.2125,0.27296) (0.225,0.27095) (0.2375,0.26967) (0.25,0.26947) (0.2625,0.27067) (0.275,0.2735) (0.2875,0.27801) (0.3,0.28408) (0.3125,0.2916) (0.325,0.30041) (0.3375,0.3105) (0.35,0.32191) (0.3625,0.33475) (0.375,0.34914) (0.3875,0.36523) (0.4,0.38362) (0.4125,0.4058) (0.425,0.43406)};\addlegendentry{both, iteration 9}
\end{axis}
\end{tikzpicture}
\caption{Iteration from the two guesses $V=\am=0.1$ and $V=\ap=10$. Left: largest absolute difference between the two functions $V(t,\cdot)$ at the last time step $t=1-\frac1{120}$, over the interval that contains the central $99\,\%$ of the prices at this time. Right: the two functions on this interval after one and after three iterations. After nine iterations they cannot be distinguished. The first curve that starts from $10$ is constant at the right, because the simulated prices do not reach this region.}
\label{fig:picard}
\end{figure}

Figure~\ref{fig:picard} shows that the two sequences meet, for $\rho=-1$, $\rho=-0.7$ and $\rho=1$. After one iteration they differ by more than $8$, and after nine iterations by less than $10^{-4}$. This is an observation for one discretized model with a finite number of paths. Our proofs do not show that the iteration converges.

\FloatBarrier
\section{Open questions}\label{sec:open}

\begin{enumerate}
\item \textbf{The initial time.} In continuous time, Theorem~\ref{thm:continuous} reduces uniqueness to an arbitrarily short initial period, as~\cite[Theorem~2.4(i)]{Rubtsov2026b} does for one diffusion factor and for Markov chains if $\sigma$ is smooth. Suppose that the volatility moves from the time $0$ on. For a known initial price, uniqueness is proved for one diffusion factor with $\sqrt r\le\frac{27}4$ and for most Markov chains (Table~\ref{tab:literature}), and it is open in general. If $A_0$ is known, then $V(t,x)$ is close to $A_0$ for small $t$ and $x$ near $x_0$. For $x\ne x_0$, however, the event $\{X_t\approx x\}$ is rare, and the value of $A_t$ on this event is governed by a large deviation problem that contains $V$ itself. If $A_0$ is random, then already the conditional law of $A_0$ given $X_t=x$ depends on $(x-x_0)/\sqrt t$ and has to be found from a fixed-point equation. In both cases one has to show that two calibrated models have the same behavior as $t\to0$. The constants of Theorem~\ref{thm:regularity} are not uniform in this limit.
\item \textbf{Perfect correlation.} For $|\rho|=1$ in continuous time the regularity theorem holds, but the price given the scenario has no density, and the second energy has no dissipation. Theorem~\ref{thm:dates} covers every grid of dates, with constants that depend on the grid. It needs condition (R), which excludes for example $A_k=f(B_{t_k})$ with a discontinuous function $f$, and volatilities that are not a function of $B$ and of independent noise. We do not know whether uniqueness can fail without this condition.
\item \textbf{Volatilities without bounds.} The circle around $[\am,\ap]$ and the analytic functions of Section~\ref{sec:family} use $0<\am\le\ap<+\infty$. For the Heston and the Bergomi models without caps, calibrated models exist for every $\rho\in[-1,1]$ as limits of capped models~\cite[Theorem~1.3]{PortierParticle}, but uniqueness is not known for a known initial price. If it were proved, the same theorem would give the convergence of the particle method to the unique model as the caps are removed.
\item \textbf{Rates.} Theorem~\ref{thm:synthesis} gives the stability of the model and the convergence of the particle method without rates. A quantitative version of the energies would bound the distance of two models by the distance of their local volatilities, and it could be a step towards a rate for the particle method.
\item \textbf{Integrands without bounds.} Condition (H3) assumes that the integrands $g_j$ are bounded. The rough Heston model, in which the integrand is the square root of the variance, is covered only with caps in its coefficients.
\item \textbf{Several assets and stochastic interest rates.} The energy of the primitives and the doubling theorem are used here for one price. With a stochastic interest rate the calibration condition contains a second conditional expectation.
\end{enumerate}

\section*{Declarations}

\noindent\textbf{Data and code.} The script of Section~\ref{sec:numerics} and its results are available at \url{https://github.com/AdrienPortier/lsv-uniqueness-in-law}. The market is synthetic.

\noindent\textbf{Funding.} This work received no external funding.

\noindent\textbf{Use of AI tools.} Anthropic Claude assisted with the mathematical development, the proof review, the numerical illustration, the comparison with the literature, and the writing of the manuscript. The author is responsible for the mathematical claims and the interpretation of the results.

\end{document}